\documentclass[12pt,letterpaper]{article}
\usepackage[margin=1.22in,headheight=17pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,booktabs,array,longtable,tabularx,xcolor,microtype,fancyhdr}
\usepackage[hyphens]{url}
\usepackage{hyperref}
\definecolor{ink}{HTML}{172C46}
\definecolor{link}{HTML}{145D75}
\hypersetup{pdfauthor={David Ganz},colorlinks=true,linkcolor=ink,citecolor=link,urlcolor=link,bookmarksnumbered=true}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{example}[theorem]{Example}

\newtheorem{question}[theorem]{Question}

\newtheorem{remark}[theorem]{Remark}
\allowdisplaybreaks[2]
\newcommand{\runningtitle}{Research manuscript}
\newcommand{\front}[2]{\hypersetup{pdftitle={#1}}\thispagestyle{plain}
\begin{center}\textcolor{link}{\rule{\linewidth}{1.1pt}}\par\vspace{1.1em}
{\LARGE\bfseries\color{ink}#1\par}\vspace{1.2em}
{\large David Ganz\par}\vspace{.5em}
{\small December 2026\par}
\end{center}
\begin{abstract}\noindent #2\end{abstract}
\par\vfill
\begin{quotation}\small
\noindent\textcolor{link}{\rule{\linewidth}{.5pt}}\par\medskip
\noindent\textbf{Keywords.} Rota's basis conjecture, matroid bases, conditional Ingleton inequality, pseudomodularity, rainbow bases, online placement.\par\medskip
\noindent\textbf{2020 Mathematics Subject Classification.}
Primary 05B35. Secondary 05C70, 94A17.
\end{quotation}\clearpage
\tableofcontents\clearpage}
\renewcommand{\runningtitle}{Two unrestricted final bases}
\begin{document}
\front{Two Unrestricted Final Bases in Flag-Adapted Matroid Arrays}{In a rank-$n$ matroid, suppose the first $n-2$ bases meet each flat of a fixed flag with rank increments two in a basis of that flat. We give an irrevocable row-by-row placement accepting two arbitrary further bases on separate arrivals in a fixed ambient Ingleton, almost entropic, or pseudomodular matroid. This includes every algebraic matroid. The main step uses conditional Ingleton to show that certain pairs of hyperplanes form a matching, then selects two entries using a dual matroid on the incoming row. Adjacent column spans suffice in arbitrary matroids. For represented arrays at most $n/2-1$ extra projective points protect the last row in arbitrary rank-preserving extensions. A cyclic rank-three argument gives mixed increments with joint disclosure of the final pair and a separate universal last-row theorem for overlapping triples.}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\gain}[2]{r(#1\mid #2)}
\newcommand{\con}[2]{I(#1\,;\,#2)}
\newcommand{\ccon}[3]{I(#1\,;\,#2\mid #3)}
\newcommand{\lin}[2]{\langle #1,#2\rangle}
\newcommand{\calH}{\mathcal H}
\newcommand{\calK}{\mathcal K}
\newcommand{\calB}{\mathcal B}
\newcommand{\calC}{\mathcal C}
\newcommand{\calA}{\mathcal A}
\newcommand{\calT}{\mathcal T}
\newcommand{\calP}{\mathcal P}

\section{Two unknown bases}

Let $M$ have rank $n$. A player receives a basis, writes its elements in the first row of a square, receives another basis, fills the second row, and continues. The aim is to make every column a basis. Once a row is written its order is fixed. Even if only the last two rows remain to be filled, the distinction between seeing the two bases together and seeing them separately is substantial.

Here is a situation in which the player can handle these two rows separately. Fix flats
\[
 F_0\subset F_1\subset\cdots\subset F_s,\qquad
 r(F_i)=2i,\qquad 2s=n.
\]
Call a basis \emph{adapted} if it spans each $F_i$ with its entries in $F_i$. The two entries in $F_i\setminus F_{i-1}$ then form a basis after restricting to $F_i$ and contracting $F_{i-1}$. Call this difference grade $i$.

\begin{theorem}[Two unrestricted arrivals]\label{thm:main}
Suppose $M$ belongs to any of the following classes.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Matroids satisfying Ingleton's inequality.
\item Almost entropic matroids, in particular algebraic matroids.
\item Matroids with a pseudomodular lattice of flats.
\end{enumerate}
Suppose the first $n-2$ bases are adapted to the indicated flag. The player can place every row irrevocably on arrival. The last two bases can be arbitrary bases of $M$. In particular the last basis can be chosen after the penultimate row has been placed.

The grade of each early cell can be prescribed from the flag dimensions alone. The same early placements work in every rank-preserving extension in any of the indicated classes. The ambient extension used for the two late rows must be fixed and available when the penultimate basis arrives.
\end{theorem}

No equality of the spans of two different rows in any grade is assumed. The result applies in characteristic two and also to matroids for which no vector representation is supplied. The strategy uses the ambient lattice of flats at the penultimate step. This is a full-information model for the matroid and an online model for the bases. We make no assertion here about the cost of querying this lattice.

The class assumptions in Theorem~\ref{thm:main} enter through a single implication involving four sets in a contraction. We also give results for arbitrary matroids. The most useful geometric variant is as follows.

\begin{theorem}[Adjacent complementary flats]\label{thm:near}
Group the columns into pairs $T_i$. Place the early rows so that every column in $T_i$ receives an independent pair of grade $j$ modulo $F_{j-1}$ for every $j\ne i$, with no entries of grade $i$. Write $U_i,V_i$ for the two column closures in $T_i$. If
\[
                   r(U_i\cap V_i)\ge n-3\qquad(1\le i\le s),
\]
then any two additional bases of an arbitrary matroid can be placed on separate arrivals. The same holds if the two additional bases come from a fixed rank-preserving extension disclosed at the penultimate step.
\end{theorem}

Two distinct flats of the same rank are called adjacent here when their intersection has rank one less. Equality of the flats is permitted. A sufficient condition on the input, independent of choices made within a row, is given in Section~\ref{sec:geometry}. In particular the two columns need not have the same closure. When they do have the same closure, even the ambient rank-preserving extension may change between the two arrivals, provided it retains the old matroid as a restriction.

\subsection{The main difficulty}

The first two columns of the chosen schedule omit the lowest grade. Their spans $U,V$ are complements to the same rank-two flat $F$ in the rank sense
\[
 r(U)=r(V)=n-2,\qquad r(U\cup F)=r(V\cup F)=n.
\]
A natural move takes $x,y$ from the penultimate basis $B$ for these columns. Three conditions must hold.
\begin{enumerate}
\item The rest of $B$ must be a basis modulo $F$, so the same problem can be treated at the next grade.
\item The two augmented columns must be independent.
\item The hyperplanes $H=\cl(U+x)$ and $J=\cl(V+y)$ must leave enough freedom for the final basis.
\end{enumerate}
The third condition admits a particularly useful sufficient test,
\begin{equation}\label{eq:trans-intro}
                \gain{F}{H\cap J}=2.
\end{equation}
Here $\gain{A}{C}=r(A\cup C)-r(C)$. If the two old spans coincide, two independent elements in the same quotient give this test immediately. Different old spans give different quotients. A basis in one quotient alone no longer settles the issue.

We show that the bad pairs of hyperplanes form a matching under the stated hypotheses. The graph of bad pairs has two vertex sets, the pencils of hyperplanes through $U$ and $V$. Join $H,J$ when \eqref{eq:trans-intro} fails. Familiar projective geometry suggests assigning a direction on $F$ to each hyperplane and testing if the directions coincide. An arbitrary matroid may have no point of $F$ on a given hyperplane. The rank of the intersection of the \emph{two} hyperplanes still makes sense. A conditional form of Ingleton's inequality is enough to make the matching argument work, even when there is no point to identify.

The matching property alone does not say that the player has the right pair $x,y$. Their deletion must meet a second condition, independence in a rank-two dual matroid. The heart of the proof is a selection lemma combining the graph and this dual matroid. In the only apparent obstruction, the nonloops outside one dual parallel class supply an additional edge of the graph, contradicting the matching property.

\subsection{Other results}

Three further questions concern the extent of this argument.

\begin{enumerate}
\item Is some restriction on the pair of quotients really needed for this strategy? A rank-four paving matroid in Section~\ref{sec:obstruction} has a prescribed adapted prefix of two rows which cannot accept the next two bases sequentially if both rows must leave bases modulo the first grade. The prefix satisfies the natural summed rank inequalities for two-row completion.
\item Can one combine pairs with groups of odd size? Section~\ref{sec:mixed} allows increments two and three, with a common closure requirement only at the triples when the matching criterion applies at the pairs. In particular an unrestricted top triple needs no such assumption. The two final bases in this version are supplied together.
\item What can be said about arbitrary rank-three grades in the early rows? Sections~\ref{sec:triangle}--\ref{sec:cycle} give an elementary proof for cyclic lists of rank-three bases. The final three rows of the list can be dealt with jointly after all preceding rows have been placed on arrival. Only a single pending transposition is needed in the first of the three. This yields a mixed schedule without any refinement of a triple into smaller grades.
\end{enumerate}

There is also a rank-independent transfer for groups of sizes $q$ and $q+1$ with $q$ final rows. It isolates the exact local basis rearrangements needed in larger rank. A separate proof covers the case of three final bases using rank three alone.

These are sufficient conditions for particular forms of Rota's basis problem. The general conjecture allows arbitrary input bases in every row, all disclosed together. None of our counterexamples concerns that unrestricted offline problem.

\section{Background and comparisons}\label{sec:history}

\subsection{Rows as colours}

Rota's question is commonly attributed to 1989. Huang and Rota~\cite{HR} recorded the vector-space question. In its matroid form one colours the occurrences of each input basis with a separate colour and asks for a partition into rainbow bases. This language explains why repeated entries need care. Copies from different rows are distinct occurrences but parallel in the matroid of occurrences. Thus the same underlying element cannot be used twice in a column.

For a row of $n$ elements the condition of meeting every column once is a partition constraint. For a column the condition of independence comes from the original matroid. Each type of constraint in isolation is simple. Their interaction is the difficulty. Edmonds' partition theorem~\cite{Edmonds} is useful after one has fixed a family of quotients in which an unplaced row can be partitioned. It does not by itself enforce compatibility between two rows sharing a column.

Chan~\cite{Chan} settled the rank-three square problem for arbitrary matroids. We recover this case from a two-choice argument because we also need control of unfinished columns in a longer cyclic array. Results in higher small ranks include the work of Kirchweger, Scheucher and Szeider~\cite{KSS} and the rank-five theorem reported by Uyar~\cite{Uyar}. We do not use the computer-assisted small-rank results as lemmas. At the other end of the range Montgomery and Sauermann~\cite{MS} give asymptotically tight transversal packing and covering results. Our conclusions give an exact decomposition under structural assumptions on the early bases.

\subsection{Disclosure and the online problem}

Bollen and Draisma~\cite{BD} studied the online problem over fields. Their positive results link online placements with signed counts of Latin squares. Their obstruction in odd dimension uses an adversarial choice of late bases. It is important to specify whether a claimed strategy has access to the representation, to the ranks of all subsets of a fixed matroid, or only to dependence information revealed thus far.

Ercan~\cite[Theorems 28 and 29]{Ercan} proves two results particularly close to this work. With increments one or two, an adapted prefix of $n-1$ bases in an arbitrary matroid admits an online placement accepting every last basis in every rank-preserving extension. For vector spaces of characteristic zero, increments one less than primes allow up to the smallest increment in arbitrary late bases, all placed online. The signed-count criterion in that work also permits other fields when the relevant counts survive in the field. In particular the characteristic-zero vector case of our equal-pair conclusion already follows from that theorem.

Our two-row argument concerns different contractions of a common matroid. It uses a graph of hyperplanes and ranks of sets, without signs. Its scope includes all algebraic matroids via an information inequality. A further gain is that the late-row proof applies to \emph{any} placement satisfying the stated column conditions. A proof by choosing a successful early schedule alone would leave this assertion open. In the vector case we give a proof of the local assertion directly from projections, including in characteristic two.

Uyar~\cite[Sections 2, 3 and 12]{Uyar} studies rank-five placements accepting two later bases, capacity inequalities in quotients, and protection in larger matroids. That work distinguishes simultaneous disclosure of the last pair from placement of the prefix. We will see how requiring a separate basis in a quotient can be too strong even in rank four at a fixed prefix.

\subsection{Blocks, exceptions and flags}

The following recent works provide useful comparisons. We separate their hypotheses because declarations about the number of exceptional rows can hide different restrictions on the remaining rows.
\begin{itemize}
\item Schubr~\cite{Schubr} uses partition exchange to reduce the case of $n-k$ equal bases and $k$ exceptional bases to smaller block problems. There is an immediate common reference basis in that setting. In the present setting even the higher-grade parts of two early rows may span different flats.
\item Davis~\cite{Davis} treats joint completion after deleting pairs from a reference basis. There the graph on reference elements can be a union of arbitrary cycles. The same collection of notes studies alternating coefficients along complete flags. Our graph is a graph on two pencils of hyperplanes. Its edges record simultaneous loss of rank in a contraction. A reference basis for all the column closures is unnecessary.
\item Lin~\cite{Lin} considers three repeated bases with arbitrary multiplicities, using rank inequalities to finish by partition. The use of contraction inequalities is related. The multiplicity assumption and the disclosure model differ.
\item Ercan~\cite[Theorem 15.1 and Corollary 15.2]{Saturation} also gives a placement on arrival for equal increments $d$ when the $a$ grades are representable in characteristic zero and $a\ge\lceil d/2\rceil$. This uses all $ad$ rows adapted to the flag. In a vector space the final basis can be arbitrary.
\item Farhat~\cite[Theorems 1 and 2]{Farhat} proves the cyclic rank-three placement and a flag result for increments at most three, together with a universal last row for binary rank-three layers. We credit the cyclic existence statement to that work. Our proof below gives an explicit partial online protocol as well as the rearrangement. We use it with a compressed schedule in which several cells of a grade are grouped across columns. No binary restriction occurs in that argument.
\end{itemize}

Farhat's first theorem uses the cyclic lemma of Section~2 of that paper. Its proof can choose a starting pair by inspecting the cycle. Here the early choices must be made before the final three bases of the cycle are known. Farhat's second theorem allows one unrestricted last basis, using binary representability on the entries of each rank-three layer. Our overlapping-triple result in Section~\ref{sec:onelast} imposes a different condition on those entries. All cyclic facts needed here are proved below. We make no claim of priority for the ordinary cyclic existence result or the ordinary fully adapted flag result.

\subsection{Rank inequalities}

Ingleton's classical inequality~\cite{Ingleton} is necessary for vector representability. There are many Ingleton matroids outside that setting~\cite{NvdP}. A weaker implication, valid for almost entropic points, appears as Corollary 1 of Kaced and Romashchenko~\cite{KR}. Their argument uses limiting information inequalities of Mat\'u\v{s}. The fact that algebraic matroids are almost entropic is due to Mat\'u\v{s}~\cite{Matus}. These results give a route from a statement about correlations of four variables to a choice of two cells of one row.

A second route uses pseudomodularity in the sense of Bj\"orner and Lov\'asz~\cite{BL}. It describes how two flats retaining the same rank increment can be intersected. The two routes are logically separate in our proof. We need no assertion comparing the full classes of matroids satisfying them.

\section{Rank conventions and fixed columns}\label{sec:notation}

\subsection{Sets, copies and minors}

Write $E$ for the ground set of $M$ and $r$ for its rank function. All matroids have finite rank. The reader may take $E$ finite throughout. For an infinite $E$, statements using the almost entropic property mean that every finite restriction has the property. Sets appearing in a particular rank inequality may always be replaced by finite bases of those sets. Intersections of flats are taken before making such replacements.

We use $A+x$ for $A\cup\{x\}$ and sometimes write $AB$ for $A\cup B$ inside a rank or information expression. A set of rank zero consists of loops. A point is a rank-one flat. In statements involving points we often use a nonloop representing a point and regard two parallel nonloops as the same point. The line through two nonparallel elements $a,b$ is
\[
                       \lin{a}{b}=\cl\{a,b\}.
\]
A line may have exactly two points.

When we put a row into a column of copies, its rank is the rank of the set of underlying elements. Equivalently we may first perform parallel extensions at each occurrence. If the same underlying element is available in two different rows, a row assignment still specifies precisely which copy was used.

For arbitrary subsets $A,C$, set
\begin{equation}\label{eq:gain}
 \gain{A}{C}=r(A\cup C)-r(C),\qquad
 \con{A}{C}=r(A)+r(C)-r(A\cup C).
\end{equation}
The first number is rank in the contraction by $C$. We retain the elements of $C$ as loops where this is convenient. The second number is the local connectivity of the sets. We use the information notation because later we apply an inequality in precisely this form. Submodularity implies
\begin{equation}\label{eq:diminish}
 C\subseteq D\quad\Longrightarrow\quad
 \gain{A}{C}\ge\gain{A}{D},\qquad
 \con{A}{C}\le\con{A}{D}.
\end{equation}
Taking closures of the separate arguments preserves both values. With a third argument the conditional local connectivity is
\begin{equation}\label{eq:cond}
 \ccon{A}{B}{C}
 = r(AC)+r(BC)-r(C)-r(ABC).
\end{equation}
It equals $\con{A}{B}$ in the contraction by $C$ and is always nonnegative.

\subsection{Reading an adapted column}

For a general flag $F_0\subset\cdots\subset F_s$, take $F_0$ to be the loops, $F_s=E$, and write $d_i=r(F_i)-r(F_{i-1})>0$. The grade matroid is
\[
                          M_i=(M|F_i)/F_{i-1}.
\]
An adapted basis contains $d_i$ members of grade $i$ forming a basis of $M_i$. Conversely, taking a basis at every grade gives an adapted basis. This follows by adding the grades in increasing order and using \eqref{eq:diminish}.

\begin{lemma}[An omitted grade]\label{lem:missing}
Suppose a column contains a basis of each grade matroid except $M_i$, and no other entries. Write $U$ for its closure. Then the column is independent and
\begin{equation}\label{eq:complement}
 r(U)=n-d_i,\qquad F_{i-1}\subseteq U,\qquad r(UF_i)=n.
\end{equation}
Moreover every basis of $M_i$ gives a basis of $M/U$.
\end{lemma}
\begin{proof}
While a grade $j$ is being added the part already present lies in $F_{j-1}$. The new part has rank gain $d_j$ even over that whole flat. Thus the column has the stated size and rank. The lower grades span $F_{i-1}$. Inserting a basis at grade $i$ restores a full column, giving the last assertion and the last equality.
\end{proof}

A useful feature of the lemma is that the omitted grade can be restored with an entirely new set of entries. In particular, two different columns omitting the same grade each permit every restoration from the grade matroid. They can nevertheless behave quite differently on elements of higher grades.

\begin{lemma}[Persistence under extension]\label{lem:extension}
Let $\widetilde M$ be an extension of $M$ of the same rank. Replace each old flat by its closure in $\widetilde M$. Inclusions and all ranks of unions of old flats are preserved. In particular \eqref{eq:complement} persists and the rank of the intersection of two such closures cannot decrease.
\end{lemma}
\begin{proof}
Choose bases of the old flats in the old ground set. Their unions have unchanged rank, and the new closures are exactly the closures of those same bases. The old intersection remains contained in the new one.
\end{proof}

There is no corresponding assertion that the rank of an intersection cannot increase. This is why a conclusion valid after an extension only at the penultimate step should be distinguished from one valid when fresh elements may be added after the penultimate placement.

\subsection{Universal acceptance of one more basis}

A general Hall criterion provides a check on the late step. It also gives a way to recognize failure independently of the particular selection method.

\begin{proposition}\label{prop:hall}
Let $H_1,\ldots,H_n$ be the hyperplanes spanned by independent columns of size $n-1$ in a fixed matroid of rank $n$. Every basis of that matroid can be placed as a last row if and only if
\begin{equation}\label{eq:global-hall}
       r\Bigl(\bigcap_{j\in J}H_j\Bigr)\le n-|J|
       \qquad(\varnothing\ne J\subseteq\{1,\ldots,n\}).
\end{equation}
\end{proposition}
\begin{proof}
For a last basis $D$, join column $j$ to the members of $D$ outside $H_j$. The number of neighbours of $J$ is $n-|D\cap\bigcap_{j\in J}H_j|$. Equation~\eqref{eq:global-hall} gives Hall's inequalities. If the equation fails, extend a basis of the offending intersection to a basis of $M$. This last basis violates the corresponding Hall inequality.
\end{proof}

In the next sections we use a local version of this principle. It will let us reserve elements for a pair of columns while leaving a basis modulo the corresponding flag flat. This reservation is a stronger requirement than completing the whole last row somehow. Its advantage is that it can be repeated in a contraction.

\section{Deleting entries from a basis}\label{sec:dual}

We isolate the bookkeeping common to all our late placements. Work in a matroid of rank $m$ with a flat $F$ of rank $d$. Given a basis $B$, we want to take $d$ elements from it in such a way that the remaining $m-d$ form a basis of $M/F$. This poses a constraint even if each selected element individually fits the column to which it will go.

\subsection{The dual matroid on the row}

Let
\begin{equation}\label{eq:dual}
              K_B=\bigl((M/F)|B\bigr)^*.
\end{equation}
Here the inside matroid has ground set $B$, including as loops any entries in $F$. It has rank $m-d$ since $B$ spans $M$. Duality gives a rank-$d$ matroid on $B$. A set $X$ of size $d$ is a basis of $K_B$ precisely when $B\setminus X$ is the required basis modulo $F$.

The dual rank formula simplifies in this setting. For every $X\subseteq B$ put $S=B\setminus X$. Then
\begin{align}
 r_{K_B}(X)
   &=|X|+\gain{S}{F}-(m-d)\notag\\
   &=r(FS)-|S|=\gain{F}{S}.\label{eq:dual-rank}
\end{align}
The last equality uses independence of $S$. In particular the amount of the flat still available above a portion of the row measures exactly how many elements can be removed from the complement of that portion.

For a flat $W$ define
\[
                         A_W=B\setminus W.
\]
The formula gives
\begin{equation}\label{eq:dual-bound}
       r_{K_B}(A_W)=\gain{F}{B\cap W}\ge \gain{F}{W}.
\end{equation}
When $W$ is a complement of $F$, its outside elements span $K_B$. When $d=2$ and $W$ is a hyperplane containing a complement, at least one nonloop of $K_B$ lies outside $W$.

\begin{example}\label{ex:dual}
Let $B=\{e_1,e_2,e_3,e_4,e_5\}$ be the usual coordinate basis and let $F$ be spanned by $e_1+e_2$ and $e_3+e_4$. Over any field the permissible deletions consist of one element of $\{e_1,e_2\}$ and one of $\{e_3,e_4\}$. The fifth element is a loop of $K_B$. Although none of the five elements belongs to $F$, the two pairs are exactly its nonloop parallel classes in $K_B$.
\end{example}

\subsection{A complement of arbitrary rank}

We record the elementary partition argument used when all columns in a group begin with the same span.

\begin{lemma}[One complement]\label{lem:one}
Suppose $r(U)=m-d$ and $r(UF)=m$. Every basis $B$ admits a decomposition $B=X\mathbin{\dot\cup}S$ where $X$ is a basis of $M/U$ and $S$ is a basis of $M/F$.
\end{lemma}
\begin{proof}
For $A\subseteq B$ submodularity on $AU,AF$ gives
\[
       r(AU)+r(AF)\ge r(AUF)+r(A)=m+|A|.
\]
Subtracting $m$ yields
\[
                      \gain{A}{U}+\gain{A}{F}\ge |A|.
\]
The matroid partition theorem for these two matroids on $B$ gives a partition into independent sets. The sum of the ranks is $m$, so both sets are bases.
\end{proof}

Equivalently the lemma finds a common basis of $K_B$ and $(M/U)|B$. This is also the ordinary two-part basis exchange principle, applied after choosing bases of the two complementary flats. Its use here is local. The set $S$ is passed to a contraction, and no exchange with the original row is needed later.

\subsection{Two hyperplanes}

Suppose $d=2$. For hyperplanes $H,J$ each leaving rank gain one for $F$, we want distinct $b,c\in B$ with $b\notin H$, $c\notin J$ and $\{b,c\}$ a basis of $K_B$. This is just the rank-two form of independent representatives.

\begin{lemma}[Two exits]\label{lem:exits}
Such $b,c$ exist for every basis $B$ if and only if $\gain{F}{H\cap J}=2$.
\end{lemma}
\begin{proof}
For sufficiency, \eqref{eq:dual-bound} shows that $A_H,A_J$ each contain a nonloop of $K_B$, and their union has rank two. If a nonloop of the first set and a nonloop of the second are never independent, all their nonloops belong to a single parallel class. This contradicts the rank of the union.

For necessity take a basis of $H\cap J$ and extend it to a basis $B$ of the matroid. Then
\[
 r_{K_B}(A_H\cup A_J)
     =\gain{F}{B\cap H\cap J}
     =\gain{F}{H\cap J}.
\]
If this number is below two, no permissible pair can leave through the two hyperplanes.
\end{proof}

The necessity concerns the requirement to leave a basis modulo $F$. It does not imply that two columns with a bad intersection cannot be part of a successful global solution. A different allocation in other columns might compensate for the lost rank. This distinction will enter the counterexample in Section~\ref{sec:obstruction}.

\section{Two pencils of hyperplanes}\label{sec:pencils}

Work now at rank $m\ge2$ with $F$ of rank two and flats $U,V$ satisfying
\begin{equation}\label{eq:pair}
 r(U)=r(V)=m-2,\qquad r(UF)=r(VF)=m.
\end{equation}
Let $\calH(U)$ denote the set of hyperplanes containing $U$, and similarly for $\calH(V)$. These are the two pencils. For $b\notin U$ write $h(b)=\cl(U+b)$. For $c\notin V$ write $j(c)=\cl(V+c)$. Different points of $M/U$ correspond exactly to different members of $\calH(U)$. The same statement holds on the right.

\begin{definition}\label{def:bad}
Let $G(F;U,V)$ be the bipartite graph on $\calH(U),\calH(V)$ in which $H$ and $J$ are adjacent if
\begin{equation}\label{eq:edge}
                         \gain{F}{H\cap J}=1.
\end{equation}
When $U=V$ the two copies of the pencil are still distinct vertex sets.
\end{definition}

Every hyperplane in either pencil has gain one for $F$, by \eqref{eq:pair}. Hence the gain at an intersection is one or two. We call an edge a bad pair since it is exactly the obstruction in Lemma~\ref{lem:exits}. For later use notice that
\begin{equation}\label{eq:edge-witness}
 S\subseteq H\cap J,\qquad\gain{F}{S}=1
 \quad\Longrightarrow\quad HJ\text{ is an edge}.
\end{equation}
Here and below the notation for an edge is distinguished from a union by context.

\subsection{The selection lemma}

\begin{theorem}[Selection across different quotients]\label{thm:select}
Suppose the graph $G(F;U,V)$ is a matching, with isolated vertices allowed. Given a basis $B$, there are $x,y\in B$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $B\setminus\{x,y\}$ is a basis of $M/F$ and $x\ne y$.
\item $x\notin U$ and $y\notin V$.
\item $h(x),j(y)$ are not adjacent in $G(F;U,V)$.
\end{enumerate}
Thus whatever basis arrives next, one can take an entry for each augmented column while leaving a basis modulo $F$ in that row as well.
\end{theorem}

\begin{proof}
Write $K=K_B$. Discard loops of $K$ provisionally and partition the remaining elements into parallel classes. For each such class $C$ make two lists of hyperplanes, with repeats suppressed,
\[
        L_C=\{h(b): b\in C\setminus U\},\qquad
        R_C=\{j(b): b\in C\setminus V\}.
\]
A left label in class $C$ and a right label in class $D\ne C$ can be realized by two different elements forming a basis of $K$. Our task is to find such labels which are not adjacent.

First, each side has labels in at least two classes. Indeed by \eqref{eq:dual-bound} the sets $A_U$ and $A_V$ each have rank two in $K$.

Second, each side has at least two distinct labels. For example, if every left label is $H$, then every nonloop of $K$ lies in $H$, including those lying in $U$. This would give $r_K(A_H)=0$, contradicting $\gain{F}{H}=1$ and \eqref{eq:dual-bound}. The same reasoning works on the right.

Suppose no successful selection exists. Then
\begin{equation}\label{eq:cross}
              L_C\times R_D\subseteq E(G)\qquad(C\ne D).
\end{equation}
For each $C$ some right label occurs in a class different from $C$. Its degree is at most one, so $|L_C|\le1$. By symmetry $|R_C|\le1$.

Choose two classes $C,D$ with distinct left labels $H_C,H_D$. A right label in a third class would be adjacent to both. It follows that the right labels occur only in $C,D$, and by the two observations above both occur and are distinct. Denote them by $J_C,J_D$. We now have edges $H_CJ_D$ and $H_DJ_C$. The same argument with sides exchanged excludes any left label outside $C,D$.

Consider the set $S=B\setminus D$. All its nonloops in $K$ are in $H_C\cap J_C$. Indeed members of $C$ lie in the two hyperplanes by construction and members of any further nonloop classes must be in $U\cap V$. A loop of $K$ could conceivably lie outside either hyperplane. To address this point we remove the loops from $S$ before using \eqref{eq:edge-witness}. Let $Z$ be the set of all loops of $K$ and put
\[
                         S'=B\setminus(D\cup Z).
\]
We have $S'\subseteq H_C\cap J_C$ and, by \eqref{eq:dual-rank},
\[
                        \gain{F}{S'}=r_K(D\cup Z)=1.
\]
Thus $H_CJ_C$ is also an edge. This contradicts the matching property at $H_C$ and proves the existence of $x,y$. The last assertion is Lemma~\ref{lem:exits}.
\end{proof}

\begin{remark}
The removal of $Z$ in the proof matters. Loops of the dual need not lie in either of the old column spans. They are precisely the members of $B$ that must remain in every basis of $(M/F)|B$. Their disappearance from the witness causes no rank loss in the dual calculation.
\end{remark}

\subsection{An exact local test}

The existence of the matching is a sufficient condition independent of $B$. For a specified $B$ we have an exact test even when the graph has vertices of high degree.

\begin{proposition}\label{prop:exact}
There is an assignment of two members of $B$ to the two columns which leaves a basis modulo $F$ and accepts every further row with the same reservation if and only if there exist two distinct nonloop classes $C,D$ of $K_B$ with
\[
                        L_C\times R_D\not\subseteq E(G).
\]
\end{proposition}
\begin{proof}
The classes describe exactly the pairs with the required deletion property. The lists impose independence of the augmented columns. Lemma~\ref{lem:exits} makes nonadjacency necessary and sufficient for the remaining universal requirement.
\end{proof}

This gives a smaller sufficient hypothesis in Theorem~\ref{thm:select}. It is enough to have maximum degree at most one in the graph induced on the labels actually appearing in the lists. All witnesses constructed in the proof have both endpoints in that induced graph. The rank of an intersection in constructing the graph must still be taken in the ambient matroid. Looking only at the elements of the current row could hide an edge.

\subsection{Two tests using visible points}

The graph can sometimes be determined without checking every member of the pencils.

\begin{proposition}\label{prop:point}
If $H\in\calH(U)$ contains a point $p$ of $F$ and $J\in\calH(V)$ contains a point $q$ of $F$, there is an edge when $p=q$. If $F$ is a modular flat, every hyperplane of either pencil contains just one point of $F$ and the edge condition is exactly $p=q$.
\end{proposition}
\begin{proof}
A common point witnesses \eqref{eq:edge-witness}. Recall that modularity of $F$ means
\[
                    \con{F}{A}=r(F\cap A)
\]
for every flat $A$. Applied to each hyperplane this gives its unique point, and applied to the intersection it gives the edge test.
\end{proof}

In the modular case no two members of a pencil can have the same point of $F$, since their intersection is the pencil's centre, of gain two. The graph is therefore a matching. For a nonmodular $F$, two visible points alone do not justify using the converse in Proposition~\ref{prop:point}. The rank formula avoids this issue.

\section{Conditional Ingleton and the matching property}\label{sec:ingleton}

We give a criterion depending only on ranks of unions. It has the advantage that it can be applied also to a restriction of a larger geometry. The rank of an intersection can change under restriction, but the four-set inequalities in this section can simply be tested on the sets of the restriction.

\subsection{The rank implication}

Define the Ingleton expression with the arguments in the following order,
\begin{equation}\label{eq:ing}
 \Delta(A,B;C,D)
 =\ccon{C}{D}{A}+\ccon{C}{D}{B}+\con{A}{B}-\con{C}{D}.
\end{equation}
Ingleton's inequality is $\Delta(A,B;C,D)\ge0$. We use the implication
\begin{equation}\label{eq:ci}
 \ccon{A}{C}{D}=\ccon{A}{D}{C}=0
              \quad\Longrightarrow\quad \Delta(A,B;C,D)\ge0 .
\end{equation}
The order is important. The two vanishing quantities share the argument $A$, and the arguments $C,D$ are exchanged in the conditioning position.

\begin{lemma}[An excluded rank pattern]\label{lem:information}
Suppose $G(F;U,V)$ has a vertex $H\in\calH(U)$ of degree at least two. Then there exist flats $S,T\subseteq H$ for which
\begin{align}
 \gain{F}{S}=\gain{F}{T}=\gain{F}{ST}&=1,\label{eq:loss}\\
 \gain{S}{V}=\gain{T}{V}&=1,\qquad\gain{ST}{V}=2.\label{eq:separation}
\end{align}
For these flats \eqref{eq:ci} fails with $(A,B,C,D)=(F,V,S,T)$ and $\Delta(F,V;S,T)=-1$.
\end{lemma}
\begin{proof}
Choose distinct neighbours $J_1,J_2$ and take
\[
                  S=H\cap J_1,\qquad T=H\cap J_2.
\]
The first two gains in \eqref{eq:loss} follow from adjacency. Since $S\subseteq ST\subseteq H$, the gain at $ST$ lies between one and one. Neither $S$ nor $T$ can be contained in $V$ as the gain at $V$ is two. Each spans the corresponding hyperplane together with $V$. The two hyperplanes are distinct, so together they span the entire matroid. This proves \eqref{eq:separation}.

Subtraction of the gains in \eqref{eq:loss} gives both conditional zeros in \eqref{eq:ci}. The three gains in \eqref{eq:separation} give $\ccon{S}{T}{V}=0$. Also $\con{F}{V}=0$ by \eqref{eq:pair}. The identity
\begin{equation}\label{eq:interaction}
 \con{S}{T}-\ccon{S}{T}{F}
   =\con{F}{S}+\con{F}{T}-\con{F}{ST}
\end{equation}
follows by expanding the ranks. Here its right side is $1+1-1=1$. Substitution in \eqref{eq:ing} gives the claimed violation.
\end{proof}

\begin{corollary}\label{cor:ci}
If \eqref{eq:ci} holds in the ambient matroid then $G(F;U,V)$ is a matching. It suffices to require \eqref{eq:ci} for $A=F$, $B\in\{U,V\}$ and pairs of flats contained in a common hyperplane from the other pencil.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:information} on both sides.
\end{proof}

The local restriction in the corollary is useful in forming examples. The ambient matroid can violate Ingleton's inequality elsewhere. For a specific pair of columns the two displayed rank patterns are the only ones the proof has to exclude.

\subsection{Ingleton matroids and contractions}

If $M$ is Ingleton, every contraction is Ingleton. Indeed for sets in $M/W$ replace each of $A,B,C,D$ in the original matroid by its union with $W$. The unconditioned terms $\con{A}{B}$ and $\con{C}{D}$ both increase by $r(W)$ compared with their contracted versions. The conditioned terms do not change. Thus the expression on the enlarged sets is precisely the expression in the contraction. The same substitution preserves the zero conditions in \eqref{eq:ci}.

\begin{proposition}\label{prop:ci-contraction}
If \eqref{eq:ci} holds for all quadruples of subsets of $M$, then it holds in every minor of $M$.
\end{proposition}
\begin{proof}
The preceding substitution proves the assertion for contraction. Deleting elements makes no change to ranks of subsets of the remaining elements.
\end{proof}

For completeness we recall a geometric proof in the linear case. Replace four sets of vectors by their spans. Write $P=C\cap D$. Then $\dim P=\con{C}{D}$. The image of $P$ in the quotient by $A$ lies in the intersection of the images of $C,D$, whence
\[
                 \ccon{C}{D}{A}\ge\dim P-\dim(P\cap A).
\]
The same argument works with $B$. Also
\[
 \dim(P\cap A)+\dim(P\cap B)\le \dim P+\dim(A\cap B).
\]
Adding proves Ingleton's inequality. This argument uses ordinary vector subspaces, which need not all be spanned by subsets of the represented matroid.

\subsection{Almost entropic matroids}

Take finite-valued random variables indexed by a finite set $E$. The function $X\mapsto H((Z_e)_{e\in X})$, with $H$ Shannon entropy, is an entropy function. We use the usual closed cone of almost entropic functions. One may take limits of positive multiples of entropy functions. The equivalent formulation with the closure of the entropy region also works here. A finite matroid is almost entropic if its rank function belongs to this cone.

Given subsets $A,B,C,D$, group the random variables indexed by each into four tuple-valued variables, allowing overlap. The entropy of a selection of the four tuples is the entropy of the corresponding union. Thus the function on the four labels obtained by taking ranks of unions is almost entropic whenever the original rank function is. This step only uses preservation of linear identities under passage to the limit and the fact that duplication inside a tuple does not change entropy.

The input we need from information theory is the following result.

\begin{theorem}[Kaced and Romashchenko, {\cite[Corollary 1, inequality $(I4')$]{KR}}]\label{thm:kr}
For an almost entropic function of four variables, with $I$ denoting its mutual and conditional mutual informations, implication \eqref{eq:ci} holds.
\end{theorem}

It is essential here that the theorem covers the closed cone. Exact conditional independence in a limit need not hold at any of the approximating distributions. Therefore an assertion about distributions satisfying the two zero conditions exactly could not be substituted into the preceding paragraph without additional justification.

\begin{corollary}\label{cor:ae}
The graph $G(F;U,V)$ is a matching in every contraction of an almost entropic matroid. This applies in particular to every contraction of an algebraic matroid.
\end{corollary}
\begin{proof}
Grouping variables and applying Theorem~\ref{thm:kr} gives \eqref{eq:ci}. Use Proposition~\ref{prop:ci-contraction} and Corollary~\ref{cor:ci}. The algebraic assertion follows from Mat\'u\v{s}'s theorem that every finite algebraic matroid is almost entropic~\cite[Theorem 1]{Matus}. For an infinite ground set any quadruple and any contracted set used in these rank comparisons can be replaced by finite spanning subsets.
\end{proof}

\subsection{Why the two zeros arise}

The obstruction of Lemma~\ref{lem:information} has a useful interpretation entirely in terms of ranks. Each of $S$ and $T$ accounts for one unit of the rank of $F$. Together they still account for just one unit. Consequently the gain in knowledge of $F$ from $S$ after $T$ is zero and the gain from $T$ after $S$ is zero. Modulo $V$, however, the two sets would account for different points of a rank-two matroid. They would have zero local connectivity there. The conditional inequality is precisely strong enough to rule out this separation.

In particular no assertion that every almost entropic matroid is Ingleton is used. The proof never encounters the other quadruples on which the unconditional inequality would need to be tested. Nor is an entropy description of the supplied rows required. Once the class hypothesis is known the selection uses only the ranks and the incidences of flats.

\section{Geometric criteria for arbitrary matroids}\label{sec:geometry}

\subsection{Pseudomodularity}

The next proof uses one lattice identity. Let $A,B,C$ be flats. In a pseudomodular lattice of flats the following implication holds,
\begin{equation}\label{eq:pseudo}
 \gain{C}{A}=\gain{C}{B}=\gain{C}{AB}
   \quad\Longrightarrow\quad
 \gain{C}{A\cap B}=\gain{C}{A}.
\end{equation}
For example, this follows from the pseudointersection definition in Bj\"orner and Lov\'asz~\cite[Section 1]{BL}. In the interval below $\cl(AB)$ the flats retaining the gain of $C$ at the upper endpoint have a least member. Both $A$ and $B$ retain that gain, so their meet contains the least member and retains the gain as well. This explanation also shows why the identity descends to a contraction. Flats in the contraction are the interval above the contracted flat, and rank differences there are the same as the original rank differences.

\begin{proposition}\label{prop:pseudo}
If \eqref{eq:pseudo} holds with $C=F$ for all pairs of flats contained in any one hyperplane of either pencil, then $G(F;U,V)$ is a matching.
\end{proposition}
\begin{proof}
Suppose $H$ has neighbours $J_1\ne J_2$. Use $S,T$ from Lemma~\ref{lem:information}. Equation~\eqref{eq:loss} and \eqref{eq:pseudo} give $\gain{F}{S\cap T}=1$. But $S\cap T$ is contained in $J_1\cap J_2=V$ and the gain there is two. This is impossible. Exchange the pencils for the other side.
\end{proof}

The same conclusion holds for a restriction of a rank-preserving enlargement in which these identities hold. To see this, extend the centres, the flat $F$ and the hyperplanes by closure. Two different hyperplanes remain different because their union still has full rank. An old edge remains an edge by Lemma~\ref{lem:extension} and \eqref{eq:edge-witness}. A matching in the enlarged matroid therefore restricts to a matching on the original pencils. This also explains the role of the full geometry in vector and algebraic examples.

\subsection{Centres sharing all but one rank}

A different reason for a matching is that the two pencils have centres with a large common part. This criterion refers to the centres alone.

\begin{lemma}\label{lem:rankthree}
Every graph $G(F;U,V)$ satisfying \eqref{eq:pair} in rank at most three is a matching.
\end{lemma}
\begin{proof}
In rank two both centres are the loop flat. Two hyperplanes have a bad intersection precisely when they are equal.

In rank three the centres are points, and $F$ and the hyperplanes are lines. If a line $H$ in the first pencil is also in the second, its intersection with any different line of the second pencil is exactly $V$, of gain two. If $H$ does not belong to the second pencil, an edge to a line $J$ requires $H\cap J$ to be a point on $F$. The rank of $H\cap F$ is at most one since $H$ and $F$ are distinct. So there is at most one choice for that point. It is different from $V$, which lies outside $F$. The line through it and $V$ is unique. The same argument applies with the two pencils exchanged.
\end{proof}

\begin{proposition}\label{prop:adjacent}
In any rank $m$, if $r(U\cap V)\ge m-3$ then $G(F;U,V)$ is a matching.
\end{proposition}
\begin{proof}
Put $W=U\cap V$ and contract $W$. The image of $F$ still has rank two since $W\subseteq U$ and $\gain{F}{U}=2$. Take the closure of this image. Both centres are complements in the contracted matroid, whose rank is at most three. Every hyperplane and every intersection in the definition of the graph contains $W$. Consequently the gains used to define the edges are unchanged. Apply Lemma~\ref{lem:rankthree}.
\end{proof}

This proof gives an explicit geometric interpretation in the adjacent case. The contraction creates a plane with two distinguished points off a distinguished line. Bad pairs are equal lines through both points or lines meeting on the distinguished line. The argument remains valid for a plane missing some of the intersection points one might expect in projective geometry.

\subsection{Checking a condition before placement}

We specialize for a moment to the flag of Theorem~\ref{thm:main}. Suppose a schedule has fixed which early cells of a column pair $T_i$ receive which grades. In each column the lower grades span $F_{i-1}$. For each $j>i$ let $P_{ij}$ be the union of all grade-$j$ elements of rows sending a grade-$j$ entry into this pair. It includes both choices even if just one of them goes to the pair. Write
\[
                   Y_{ij}=F_{i-1}\cup\bigcup_{i<h<j} P_{ih}.
\]
An easy test for equality of the final closures is
\begin{equation}\label{eq:equality-test}
                       \gain{P_{ij}}{Y_{ij}}\le2
                      \qquad(j>i).
\end{equation}
Indeed a pair in either column has gain two even over $F_{j-1}$ and $Y_{ij}\subseteq F_{j-1}$. Consequently the two selections both span the whole available grade modulo $Y_{ij}$. Induction on $j$ gives equal column closures.

The following weakening is useful for adjacent centres. Suppose there is an initial run $i<j<h$ satisfying \eqref{eq:equality-test}. At $j=h$ suppose a flat $D$ of rank one over the common preceding span is contained, modulo that span, in the closure of every allowed grade-$h$ pair for either column. Suppose for each $j>h$ the two selections span the same rank-two flat even before adding any earlier grades. The two columns now share the initial span, the additional rank from $D$, and all these later flats. These parts successively gain their full indicated ranks because the preceding parts lie in the respective earlier flag flats. The intersection therefore has rank at least
\[
       2(i-1)+2(h-i-1)+1+2(s-h)=n-3.
\]
Here $D$ may be taken in $F_h$, as it lies in the closure of entries and preceding grades from $F_h$. Presence of a fixed parallel class in every allowed grade-$h$ pair is one simple way to guarantee the condition.

For arbitrary matroids the test in Proposition~\ref{prop:adjacent} is stronger than merely asking that the union of the two centres have rank at most $m-1$. Submodularity only gives an upper bound on the rank of the intersection from the ranks of the two centres and their union. For instance two disjoint lines in a rank-three uniform restriction can lie in a common plane without sharing a point. A proof checking only the rank of a union in place of the intersection would need an additional modularity hypothesis.

\subsection{A projection version over any field}\label{sec:projection}

Let the ambient matroid be represented by spanning vectors in an $m$-dimensional space $W$ over a field $k$. Identify $F,U,V$ with their linear spans in this paragraph. There are projections
\[
                \pi_U:W\longrightarrow F,\qquad
                \pi_V:W\longrightarrow F
\]
with respective kernels $U,V$. For $x\notin U$ and $y\notin V$ the two hyperplanes of the full space have traces on $F$ equal to $k\pi_U(x)$ and $k\pi_V(y)$.

Consider the graph obtained by identifying directions in the two copies of the projective line of $F$. It is a matching. It can have more edges than the graph of the restriction because an intersection present in the full space may be absent from the ground set. The proof of Theorem~\ref{thm:select} works with this larger matching as well. Every witness \eqref{eq:edge-witness} still gives an edge of the larger graph. Thus one can select $x,y$ so that
\[
                \pi_U(x),\pi_V(y)\quad\text{are independent in }F
\]
and the rest of $B$ is a basis modulo $F$. This uses no division by two. The same two projected vectors remain independent over every extension field, so a final basis over a larger field can be accommodated after the penultimate row is fixed.

There is a useful saving when the final extension need not be represented. One new point per nonterminal pair will suffice. This is a consequence of a rank certificate that we give next.

\section{Placement and protection}\label{sec:placing}

\subsection{Certificates surviving later extensions}

\begin{lemma}[One separating point]\label{lem:onepoint}
Suppose $\gain{F}{H}=\gain{F}{J}=1$ with $r(F)=2$ and there is a point $p$ of $F$ in $H$ and outside $J$. Then $\gain{F}{H\cap J}=2$, and this equality survives taking the closures in any rank-preserving extension.
\end{lemma}
\begin{proof}
Write $S=H\cap J$. Then $p$ raises rank over $S$ and $S+p\subseteq H$. Thus
\[
                \gain{F}{S}=1+\gain{F}{S+p}\ge 1+\gain{F}{H}=2.
\]
The upper bound is $r(F)=2$. All the incidences and nonincidences used in this proof persist in an extension since they involve ranks of unions of old sets.
\end{proof}

In particular two distinct visible directions of the hyperplanes on $F$ suffice for nonadjacency, even without modularity. Modularity in Proposition~\ref{prop:point} ensured that every hyperplane of the pencils had a visible direction. In using Lemma~\ref{lem:onepoint} we need only one of the two directions.

There is a second certificate. If $H\cap J$ contains an old flat $W$ of rank $m-2$ with $\gain{F}{W}=2$ and $H\ne J$, the intersection remains exactly the closure of $W$ in any extension. Distinct hyperplanes have intersection of rank at most $m-2$, and distinctness persists. This certificate applies in particular when $U=V$ and the two selected elements are independent modulo that centre.

\subsection{From two columns to a whole row}

Here is the precise transfer that separates the choice of the prefix from the geometric condition on the late rows.

\begin{theorem}[Transfer for pairs]\label{thm:transfer}
Let $n=2s$ with a flag of increments two. Suppose $n-2$ rows have been placed into independent columns grouped in pairs $T_i$. Let their respective closures be $U_i,V_i$, containing $F_{i-1}$ and satisfying
\[
                     r(U_iF_i)=r(V_iF_i)=n.
\]
For each $i$, form the graph of Definition~\ref{def:bad} in $M/F_{i-1}$, using the images of $F_i,U_i,V_i$. If each such graph is a matching, any two further bases of $M$ can be placed sequentially.
\end{theorem}
\begin{proof}
Given the first of the two bases, put $B_1=B$. At stage $i$ the unused $B_i$ is a basis of $N_i=M/F_{i-1}$. The images of $U_i,V_i$ have corank two there. The image of $F_i$ has rank two and is complementary to both. Use Theorem~\ref{thm:select} to take $x_i,y_i$ for these columns. The unused set
\[
                    B_{i+1}=B_i\setminus\{x_i,y_i\}
\]
is a basis after contracting $F_i$ as well, hence a basis of $M/F_i$. This proves the induction assertion. The chosen entries extend their columns independently in the original matroid because $F_{i-1}$ is already contained in the closures of both columns. There is no unused element after stage $s$.

Now write $H_i,J_i$ for the two augmented hyperplanes. In the contracted matroid their intersection leaves rank gain two for the image of $F_i$. Take the last basis $D$ and repeat the induction with $D_1=D$. At stage $i$ apply Lemma~\ref{lem:exits} to $D_i$ in $N_i$, using the images of $H_i,J_i$. The two elements taken complete the respective columns. Their deletion leaves a basis $D_{i+1}$ of $M/F_i$. This finishes the last row with every earlier decision fixed.
\end{proof}

The order in this proof is the order of the flag. Within each input row the player may make all choices before writing the row. The second pass uses only the chosen hyperplanes and the current basis. There is no need to keep a copy of the first pass's dual matroids, which were constructed from a different basis.

\subsection{Scheduling the paired prefix}

We give a direct schedule that uses no prospective information about the pairs of bases. Number the pairs of columns by $\mathbb Z/s\mathbb Z$ and use the same indexing for the grades, preserving the ordinary flag order when reading the resulting columns. Split the early rows into consecutive pairs, with offsets $a=1,\ldots,s-1$.

In the two rows of offset $a$, send grade $j$ to $T_{j-a}$. Each row fills two cells in every column pair and uses each grade once as a two-element set. A given pair $T_i$ receives every foreign grade once as a pair of rows. In the first of the two rows split the entries arbitrarily. In the second row match the two new entries to the two existing entries to obtain nonparallel pairs in $M_j$. An element of either row can be parallel to at most one element of the other row since each pair is independent. Hence the allowed bipartite graph on the two pairs has a perfect matching.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use the paired schedule. Lemma~\ref{lem:missing} verifies the column hypotheses of Theorem~\ref{thm:transfer}. Ingleton matroids satisfy the matching property in the required contractions by Corollary~\ref{cor:ci} and Proposition~\ref{prop:ci-contraction}. Corollary~\ref{cor:ae} applies to the second class. Proposition~\ref{prop:pseudo} applies to the third by preservation of \eqref{eq:pseudo} on upper intervals. Apply Theorem~\ref{thm:transfer}. If an extension is supplied before the late rows, take the new closures first and use Lemma~\ref{lem:extension} in that matroid.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:near}]
The prescribed early placements satisfy Lemma~\ref{lem:missing}. The two old centres contain $F_{i-1}$, so in $M/F_{i-1}$ their intersection has rank at least
\[
                 n-3-r(F_{i-1})=r(M/F_{i-1})-3.
\]
Proposition~\ref{prop:adjacent} gives the matching, and Theorem~\ref{thm:transfer} finishes the proof. The lower bound on the rank of an intersection persists in an extension by Lemma~\ref{lem:extension}.
\end{proof}

\subsection{A smaller set of projective witnesses}

Ercan~\cite[Theorem 34]{Ercan} gives a protection theorem for represented configurations with independent hyperplane normals. For $n$ such normals at most $n-2$ additional projective points are sufficient to protect a final row in every rank-preserving matroid extension. The bound applies to general configurations of hyperplanes. For our flag placements there is a different bound.

\begin{theorem}[Protection along the flag]\label{thm:protect}
Suppose the initial configuration and the penultimate row are represented over the same field. Under the hypotheses on the flag and the early columns in Theorem~\ref{thm:transfer}, the penultimate row can be placed so that at most
\[
                         s-1=\frac n2-1
\]
additional projective points suffice for the final row in every rank-preserving matroid extension of the enlarged configuration. One may replace $s-1$ by the number of pairs with distinct centres. Pairs in which one selected trace already has a representative on the grade also require no new point.
\end{theorem}

\begin{proof}
Use the full-space choice in Section~\ref{sec:projection} in each of the contractions. All the selected pairs have distinct projected directions there. In a pair with distinct centres, choose a nonzero vector in the first projected direction. It lies in the linear space for $F_i$ modulo the space for $F_{i-1}$. Lift it to a vector of the space for $F_i$. Both column hyperplanes contain the space for $F_{i-1}$, so every such lift belongs to the first augmented hyperplane and misses the second. Adjoin its projective point if no such witness is present.

After any rank-preserving extension of this enlargement, apply Lemma~\ref{lem:onepoint} in $M/F_{i-1}$ for each of these pairs. Here and in this paragraph the notation for the flats denotes their closures in the extension. Pairs with coincident centres use the second certificate above. The last pair of columns always has coincident centres since $F_{s-1}$ already has rank $n-2$. This gives the count. Now the second pass of Theorem~\ref{thm:transfer} applies unchanged.
\end{proof}

The points can be selected after the penultimate basis arrives and before the last basis is specified. They depend on the penultimate placement. The assertion permits a nonrepresentable final extension and does not require the new basis itself to be given by vectors. If successive extensions remain compatible linear representations, the projection argument alone needs no added points.

\begin{corollary}\label{cor:commonpair}
For any matroid, if every pair has a common centre, the two final bases can arrive separately even in successive rank-preserving extensions.
\end{corollary}
\begin{proof}
Use Lemma~\ref{lem:one} at each stage to choose two elements independent over that centre, placing them in either order. The two resulting hyperplanes are distinct and share their old centre of corank two. The second certificate survives every extension, so the last pass applies.
\end{proof}

\subsection{An example with widely separated centres}

The intersection hypothesis in Theorem~\ref{thm:near} is only one way to obtain the matching. Here is a family where it fails already at the first grade and no common span of higher entries is available. In dimension four take coordinate vectors $a,b,c,d$ and let $F=\langle a,b\rangle$. Higher pairs in the first two rows are
\[
                         (c,d),\qquad(c+a,d+b).
\]
In both rows take $a,b$ as the lower pair. The quotient by $F$ forces $c$ to be paired with $d+b$ and $d$ with $c+a$ in the two columns omitting the lower grade. Those two linear spans have zero intersection. Indeed an equality
\[
              \alpha c+\beta(d+b)=\gamma d+\delta(c+a)
\]
forces $\beta=\delta=0$ from the lower coordinates, then $\alpha=\gamma=0$. The corresponding pair of centres therefore fails the rank-one intersection bound in rank four. Theorem~\ref{thm:main} still applies over every field.

In larger even dimension retain these choices for one offset at grades one and two, and take the higher grades from a fixed coordinate basis in a complementary summand. At all other offsets the grades can also be taken from the coordinate basis. In the first pair the two centres then meet in rank $n-4$, contributed by the higher summand. This example separates the geometric tests even when the two changed entries differ from fixed coordinate choices only by vectors in the lowest grade.

\section{A rank-four obstruction at a fixed prefix}\label{sec:obstruction}

We construct a single matroid and a single adapted placement for which a sequential strategy requiring both rows to leave bases modulo the first grade fails. The example also tests the use of the contraction in the definition of $K_B$. We will see exactly which two classes must be used and which conflicting pairs arise.

\subsection{A paving construction}

Take seven disjoint two-element sets
\[
                       F,\ U,\ V,\ C_0,\ C_1,\ D_0,\ D_1.
\]
Subscripts on $C,D$ will be read modulo two. For a two-element set denoted by a capital letter, its two elements may be denoted by the corresponding lower-case letter with a superscript $1$ or $2$. Designate the following eight sets as blocks,
\begin{equation}\label{eq:blocks}
 \begin{gathered}
             F C_0,\quad F C_1,\quad F D_0,\quad F D_1,\\
             U C_0D_0,\quad U C_1D_1,\quad
             V C_0D_1,\quad V C_1D_0 .
 \end{gathered}
\end{equation}
Juxtaposition means union. Any two different blocks intersect in at most two elements. Declare every set of size at most three independent. Declare a four-set independent if it is contained in none of the eight blocks. Larger sets are dependent.

\begin{lemma}\label{lem:paving}
This independence system is a rank-four paving matroid. All the displayed two-element sets are rank-two flats, and the designated blocks are hyperplanes.
\end{lemma}
\begin{proof}
Heredity is immediate. For augmentation the only case needing a check is an independent triple $I$ and an independent four-set $J$. If no element of $J\setminus I$ augments $I$, each belongs to a block containing $I$. At most one block contains $I$ since different blocks intersect in at most two elements. Thus $J$ would be contained in that block, impossible. There exists an independent four-set, for example $UV$. All triples are independent, giving the paving assertion and the assertion about pairs. Every designated block has rank three, and a triple in it together with any external element is independent by the same uniqueness argument.
\end{proof}

In particular $UF,VF,C_0C_1,D_0D_1$ are bases. The sets $F C_i,F D_i$ are planes, so in the contraction by $F$ the four pairs $C_0,C_1,D_0,D_1$ are four distinct parallel classes. In the contraction by $U$ the pairs $C_i,D_i$ are identified, in the sense that all their members lie in one parallel class. In the contraction by $V$ the identifications are $C_i,D_{1-i}$. The two classes from the two choices of $i$ remain distinct in each contraction.

\subsection{The prescribed columns}

Place two adapted rows for the flag of increments two with intermediate flat $F$ as follows.
\[
\begin{array}{c|cccc}
       &1&2&3&4\\ \hline
   1&u^1&v^1&f^1&f^2\\
   2&u^2&v^2&f^2&f^1
\end{array}
\]
Each row is a basis by inspection of the blocks. The two occurrences in either of the first two columns are independent modulo $F$. The four column closures are $U,V,F,F$.

Give the player the basis $B=C_0C_1$ as the third row. If the third row must leave a basis modulo $F$ for columns three and four, it must send one member of $C_i$ to column one and a member of $C_{1-i}$ to column two for some $i$. The two augmented hyperplanes are $UC_iD_i$ and $VC_{1-i}D_i$. They intersect in $D_i$, with gain one for $F$.

Supply the basis $D=D_0D_1$ as the fourth row. Neither member of $D_i$ can go to either of the first two columns. Both are therefore forced into columns three and four. This pair has rank only one modulo $F$.

\begin{proposition}\label{prop:bad-example}
In the displayed matroid and prefix it is impossible for both late rows $B,D$ to leave bases modulo $F$ for the last two columns, even with simultaneous disclosure. The matching property fails. Nevertheless the third row $B$ admits a placement accepting every fourth basis in this matroid when the fourth row need only complete the columns.
\end{proposition}
\begin{proof}
The first assertion was just proved. For each $i$, the left hyperplane $UC_iD_i$ has bad intersections with both right hyperplanes. Its intersection with $VC_iD_{1-i}$ contains $C_i$ and its intersection with $VC_{1-i}D_i$ contains $D_i$. Thus the graph contains a four-cycle.

To see the last assertion, orient $B$ so that the four augmented hyperplanes are
\[
                UC_0D_0,\quad VC_1D_0,\quad FC_0,\quad FC_1.
\]
Any two intersect in at most two elements. Every three have empty intersection. The Hall criterion in Proposition~\ref{prop:hall} holds. In particular the two members of $D_0$ that were forced into the last two columns do complete those columns individually, even though they are parallel modulo $F$.
\end{proof}

\subsection{The summed capacity inequality}

For an independent prefix of $n-2$ rows with closures $W_1,\ldots,W_n$, suppose two copies of every basis can complete it. Then for every $S\subseteq E$ one necessarily has
\begin{equation}\label{eq:capacity}
                       \sum_{j=1}^n\gain{S}{W_j}\ge 2r(S).
\end{equation}
Indeed choose a basis extending an independent subset of $S$ of size $r(S)$, and repeat it twice. Each column can accept at most $\gain{S}{W_j}$ of the marked occurrences. The inequality appears in terms of quotient ranks in Uyar's rank-five work~\cite{Uyar}.

The example above passes this necessary condition. More generally it holds for all the paired prefixes of Theorem~\ref{thm:transfer} even if the graphs are arbitrary. To verify this, take any one of the two centres $W$ for group $i$. Submodularity on $SW$ and $SF_i$ gives
\[
 r(SW)+r(SF_i)\ge n+r(SF_{i-1}),
\]
because $WF_i$ spans and $W$ contains $F_{i-1}$. Thus
\begin{equation}\label{eq:telescope}
          \gain{S}{W}\ge 2+r(SF_{i-1})-r(SF_i).
\end{equation}
Summing twice per group proves \eqref{eq:capacity}. This argument remains valid for any $S$ in any rank-preserving extension.

Consequently the failure of separate reservations is not detected by the summed capacity inequality. The inequality counts rank units across all columns together, whereas the reservation requires a particular two-element set in each row to be independent in an additional quotient. The example gives a reason to keep these two requirements distinct in attempts to remove the matching hypothesis.

\subsection{The four-set inequality in the example}

Take $H=UC_0D_0$ and its two neighbours as in the proof of Proposition~\ref{prop:bad-example}. The sets $S=C_0,T=D_0$ satisfy
\[
 \gain{F}{C_0}=\gain{F}{D_0}=\gain{F}{C_0D_0}=1,
 \qquad
 \gain{C_0D_0}{V}=2.
\]
For the middle gain on the left, $C_0D_0$ has rank three, as it lies in $H$, and adding $F$ raises its rank to four. The rank over $V$ is two because $C_0,D_0$ are in different parallel classes of that contraction. This is an explicit violation of \eqref{eq:ci}. The role of a conditional information inequality in our method is therefore substantive. The matroid axioms do permit precisely the incidence pattern that this inequality forbids.

\section{When a bad intersection can be tolerated}\label{sec:tolerance}

The preceding example suggests a refinement of the local strategy. Instead of imposing the rank-two gain condition against every possible subset, one can test it only against intersections at which the remaining Hall inequalities are tight. We derive the exact version here. It can be used when the first late basis is known and its entries are being assigned from the bottom of the flag upwards.

\subsection{Tight intersections}

Let $F$ have rank two in a matroid of rank $m$. Suppose $P_1,\ldots,P_{m-2}$ are hyperplanes containing $F$ whose images in $M/F$ accept every basis of the contraction. For $I\subseteq\{1,\ldots,m-2\}$ put
\[
                       W_I=\bigcap_{i\in I} P_i,\qquad W_\varnothing=E.
\]
By Proposition~\ref{prop:hall} in the contraction,
\[
                             r(W_I)\le m-|I|.
\]
Call $I$ tight when equality holds. Consider two additional hyperplanes $H,J$ of gain one for $F$.

\begin{theorem}[Tight intersections criterion]\label{thm:tight}
The whole family $H,J,P_1,\ldots,P_{m-2}$ accepts every basis of $M$ if and only if there is no tight $I$ for which
\begin{equation}\label{eq:collision}
                         W_I\cap H=W_I\cap J
                \quad\text{has rank }r(W_I)-1.
\end{equation}
\end{theorem}
\begin{proof}
Every $W_I$ contains $F$, hence is contained in neither $H$ nor $J$. Intersecting it with either decreases rank by at least one. Thus Hall's inequalities involving neither or just one of $H,J$ are automatic. If $I$ is not tight, the decrease of one already suffices for the inequality involving both. If $I$ is tight we need a decrease of at least two when intersecting with $H\cap J$. Failure is equivalent to
\[
                        r(W_I\cap H\cap J)=r(W_I)-1.
\]
The two individual intersections are flats of rank at most $r(W_I)-1$ containing this one, hence are equal to it. This proves both directions.
\end{proof}

For the empty tight set the criterion simply requires $H\ne J$. At the other extreme, if $W_I=F$ and $I$ is tight, it prohibits a common point of $F$. Intermediate tight sets are the additional restrictions that a test using visible points alone can miss.

\subsection{Consequences for a flag}

After choosing a permissible deletion $x,y$ from a first late basis $B$, one may solve the upper problem in $M/F$ for $B\setminus\{x,y\}$, obtaining $P_i$ as above. At this stage the row is still being arranged and has not yet been made public. Theorem~\ref{thm:tight} is a complete check for the proposed arrangement. It gives a strictly weaker test than requiring the last basis to admit the same deletion pattern.

For example, in Proposition~\ref{prop:bad-example}, the residual hyperplanes are $P_1=FC_0$ and $P_2=FC_1$. Their intersection is $F$. The common intersection of $H,J$ is $D_0$, which meets neither $P_1$ nor $P_2$. For $I=\varnothing$ it has rank two rather than three. Thus none of the tight sets gives a collision. This explains the universal completion seen there without inspecting each possible last basis.

\begin{corollary}\label{cor:onebad}
Suppose the upper family has the stated universal property, $H\ne J$, and $S=H\cap J$ has $\gain{F}{S}=1$. If
\[
           r(S\cap W_I)\le r(W_I)-2
                \qquad\text{for every nonempty tight }I,
\]
the final basis may be placed globally without regard to its grades.
\end{corollary}
\begin{proof}
The empty tight set is harmless by distinctness. The displayed bound rules out \eqref{eq:collision} at every other tight set. Apply Theorem~\ref{thm:tight} and then the matching of Proposition~\ref{prop:hall}.
\end{proof}

The corollary is useful even when the set $S$ has no visible point on $F$. The higher columns may have restrictive enough intersections that no rank-one defect propagates to a violation of Hall's condition.

\subsection{A sufficient test using the remaining row}

In some cases the basis left in the contraction itself controls all tight intersections. Suppose $B'$ is a basis of $M/F$ and each $P_i$ contains $F$ and every element of $B'$ except a different single element $b_i$, which it misses. Then the tight intersections have the explicit form
\[
                   W_I=\cl\bigl(F\cup(B'\setminus\{b_i:i\in I\})\bigr).
\]
Indeed the right side has rank $m-|I|$, and the left side cannot have larger rank since adding the $b_i$ for $i\in I$ in any order gives a rank increase at every step. This argument also proves the upper universal property.

It now suffices to test $H\cap J$ against the coordinate flats in this display. In particular, if $S=H\cap J$ has rank at most $m-2$ and
\[
             \gain{\{b_i:i\in I\}}{S\cap W_I}
                 \le m-2-r(S\cap W_I)
\]
for every nonempty $I$ for which the inequality is needed, then the test succeeds. The gain on the left is $|I|$, since the smaller starting set lies in $W_I$ and the increases hold even over that larger starting set. Equivalently one can test the rank of $(S\cap W_I)\cup\{b_i:i\in I\}$ against the single bound $m-2$.

This reduction uses information about the upper solution. The graph criterion has a different advantage, since it lets the lower pair be chosen without having to know which upper solution will be used.

\subsection{A split basis that survives arbitrary extensions}

The rank-four example has a more general explanation. In the following proposition it is enough to have a small number of rank-three unions. The matroid itself need not be paving.

\begin{proposition}\label{prop:split}
Let $M$ have rank four. Suppose the four column centres are $U,V,F,F$, where $F,U,V$ have rank two and $UF,VF$ have rank four. Let the incoming penultimate basis be the disjoint union $C_0\mathbin{\dot\cup}C_1$ of two pairs. Assume
\[
        r(FC_i)=r(UC_i)=r(VC_i)=3 \qquad (i=0,1).
\]
Suppose $U\cap V$ has rank zero. The penultimate basis admits a placement accepting every final basis even in arbitrary rank-preserving extensions.
\end{proposition}
\begin{proof}
Choose $x_0\in C_0\setminus U$ leaving $z_0\in C_0\setminus F$ as follows. If $C_0$ contains a member of $F$, take that member as $x_0$. It is outside $U$ because $U$ and $F$ are complementary, and $z_0$ is outside $F$ by the rank of $FC_0$. If $C_0$ is disjoint from $F$, impose the additional condition $z_0\notin V$. This is feasible since $C_0\setminus U$ and $C_0\setminus V$ are both nonempty and cannot be the same singleton. Otherwise the other element would belong to $U\cap V$, contrary to the assumption on its rank.

Likewise choose $x_1\in C_1\setminus V$ leaving $z_1$ outside $F$, and if $C_1$ is disjoint from $F$ require $z_1\notin U$. Place $x_0,x_1,z_0,z_1$ in that order. Put
\[
    H=\cl(UC_0),\quad J=\cl(VC_1),\qquad
    P_0=\cl(FC_0),\quad P_1=\cl(FC_1).
\]
These are exactly the resulting column closures. The hyperplanes $H,J$ are distinct because together they contain the whole basis. The same holds for $P_0,P_1$. Each of $H,J$ misses some point of $F$ since it contains a complement. Thus all four are distinct.

We claim that $H\cap F$ and $J\cap F$ have no common point in any rank-preserving extension. Indeed $H\cap P_0$ contains $\cl(C_0)$ and has rank at most two by distinctness, so it equals $\cl(C_0)$. In the same way $J\cap P_1=\cl(C_1)$. Their intersection has rank zero by independence of $C_0C_1$. These arguments persist for the closures of all the displayed sets in an extension.

When $f\in F$ occurs in $C_0$, this point belongs to $H$ and misses $J$ by the claim. Lemma~\ref{lem:onepoint} gives rank gain two at $H\cap J$ for $F$. As $z_0,z_1$ are independent modulo $F$ (their closures together with $F$ give the distinct $P_0,P_1$), the two-element last-row reservation works by Lemma~\ref{lem:exits} and the rank-two matching rule. The argument is symmetric for $C_1$ meeting $F$.

It remains to treat the case where neither pair meets $F$. Now the original choice gives $z_0\in H\setminus J$, since $z_0\notin V$ and $\cl(VC_0)$ is distinct from $\cl(VC_1)$. Similarly $z_1\in J\setminus H$. These incidences persist in every extension. The two residual planes $P_0,P_1$ meet in the closure of $F$. In the criterion of Theorem~\ref{thm:tight}, the empty set cannot give a collision because $H\ne J$. The singleton corresponding to $P_i$ cannot give one because it contains $z_i$, which belongs to exactly one of $H,J$. The full set cannot give one by the claim about the common points on $F$. This proves the result.
\end{proof}

The case distinction in this proof illustrates two sources of protection. A visible point in a deficient grade supplies a local witness independent of all upper columns. When there is no such point, the members of the penultimate basis that remain upstairs can still distinguish the two hyperplanes on every relevant proper upper intersection. The last row is then matched against the whole family. In particular the proposition applies to the split basis of Section~\ref{sec:obstruction} in every extension, even though the failed reservation there is witnessed by elements of the original ground set.

\begin{corollary}
In rank four the same hypotheses on $F,U,V$ and the split basis, without a restriction on $r(U\cap V)$, suffice for a final basis in the fixed ambient matroid.
\end{corollary}
\begin{proof}
For intersection rank zero apply Proposition~\ref{prop:split}. For positive intersection rank the two centres are adjacent or equal and Proposition~\ref{prop:adjacent} applies. Use Theorem~\ref{thm:transfer} with second pair centred at $F$.
\end{proof}

\section{An elementary rank-three lemma}\label{sec:triangle}

We now turn to larger grades. All statements in this and the next section hold for arbitrary rank-three matroids, including ones with parallel elements. Independence of a triple means it is a basis in the rank-three matroid under discussion. We first analyze two overlapping unfinished columns. Doing so will allow us to fix all but one transposition in a row before seeing the last two rows of a cyclic list.

\subsection{Choosing a pivot}

We repeatedly use a simple consequence of basis exchange.

\begin{lemma}\label{lem:pivot}
Let $P$ be a point outside a line $L$ and $A$ a basis of a rank-three matroid. There is an $a\in A\setminus L$ such that $P$ together with $A\setminus\{a\}$ is a basis.
\end{lemma}
\begin{proof}
Use a representative of $P$. Its support in $A$ is the smallest subset of $A$ spanning it, namely the fundamental circuit with the representative removed, or its own singleton when it belongs to $A$. The support cannot lie in $L$. Every element of the support can be replaced by the representative. Choose one outside $L$.
\end{proof}

Notice that the choice handles two constraints at once. The point $a$ completes a column which already spans $L$. At the same time the two other entries remain independent together with the distinguished point $P$.

\subsection{Two pairs in two quotients}

Let $p,q$ be points and let $X=\{x_1,x_2\}$ and $Y=\{y_1,y_2\}$ be pairs of occurrences such that
\[
                \{p,x_1,x_2\},\qquad \{q,y_1,y_2\}
                     \quad\text{are bases}.
\]
The task is to split $X,Y$ between a column already containing $p$ and one already containing $q$. Each column receives one occurrence from each pair. A choice $i,j$ puts $x_i,y_j$ with $p$ and the two complementary entries with $q$.

\begin{lemma}[The crossing obstruction]\label{lem:crossing}
If this task is impossible, then after relabelling the pairs we have
\begin{equation}\label{eq:quadrangle}
 y_1\in\lin p{x_1}\cap\lin q{x_2},
 \qquad
 y_2\in\lin p{x_2}\cap\lin q{x_1}.
\end{equation}
Here $p,q$ are distinct, all the lines in the display are defined, neither member of $X$ is parallel to $q$, neither member of $Y$ is parallel to $p$, and $q$ lies outside $\lin{x_1}{x_2}$. The four lines in \eqref{eq:quadrangle} are pairwise distinct. Conversely, under these nondegeneracy conditions the incidences in \eqref{eq:quadrangle} obstruct all four assignments.
\end{lemma}
\begin{proof}
If $p=q$, the two pairs are bases in the same rank-two contraction. A matching of nonparallel pairs solves the problem. Thus assume $p\ne q$.

We deal first with a possible loop of $Y$ modulo $p$, say $y_1$ parallel to $p$. Then $y_2$ lies outside $\lin pq$ since $q,y_1,y_2$ are independent. We must send $y_1$ to $q$ and $y_2$ to $p$. If one member of $X$ belongs to $\lin pq$, send that member to $p$. It is not parallel to $p$, and $y_2$ lies off the line. The other member of $X$ lies off the line too, giving the required column at $q$. If neither member of $X$ belongs to $\lin pq$, either can be sent to $q$. At least one can go to $p$ with $y_2$ because $X$ is independent modulo $p$. This solves the task in both cases. By symmetry a loop of $X$ modulo $q$ is harmless as well.

Now draw the two-by-two table of choices $i,j$. Mark an entry red if $p,x_i,y_j$ are dependent and blue if the complementary triple with $q$ is dependent. In each fixed column $j$ there is at most one red mark because $Y$ has no loop modulo $p$ and $X$ is independent there. In each fixed row $i$ there is at most one blue mark by the analogous assertion for $q$. To cover the table we must have exactly two marks of each kind with no overlap. Then each row and each column contains one mark of each kind. Relabel to put red on the diagonal.

The red marks give the two incidences with $p$ in \eqref{eq:quadrangle}. The off-diagonal choices are interchanged by taking both complementary indices, so the blue marks give the incidences with $q$. Modulo $q$ the members of $X$ are in the separate classes of $y_2,y_1$. Thus $\{q,x_1,x_2\}$ is a basis as well.

The two lines through $p$ are distinct, as are the two through $q$. A line through $p$ cannot equal the line through $q$ with the other $x$-index, since it would contain $p,x_1,x_2$. If $\lin p{x_i}=\lin q{x_i}$, the point $y_i$ from the diagonal red incidence is on this line and also on the other line through $q$. It would have to be parallel to $q$, impossible. This proves the distinctness assertions. The converse follows by reading the two colours of marks backwards.
\end{proof}

The preceding obstruction involves actual points, so it can occur over a field. In three-space take $p=e_3$, $q=e_1+e_2+e_3$, $x_1=e_1$, $x_2=e_2$, $y_1=e_1+e_3$ and $y_2=e_2+e_3$. The incidences hold over every field. The vectors $q,y_1,y_2$ are independent since subtracting the last two from the first gives $-e_3$. Thus a proof that simply matches the two pairs in one quotient can fail in the other.

\subsection{A third entry forces rigidity}

Now replace the pair $Y$ by a full basis $\{y_1,y_2,y_3\}$. One of its entries must be sent to a separate column already spanning a line $L$, where $q\notin L$. The other two are to be split with $X$ as before. We assume only that $p,x_1,x_2$ form a basis.

\begin{lemma}[Forced singleton]\label{lem:forced}
If no assignment exists, exactly two entries of $Y$ belong to $L$. These two entries with $X,p,q$ satisfy the crossing obstruction of Lemma~\ref{lem:crossing}.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:pivot} choose the singleton $y_3$ outside $L$ so that $q,y_1,y_2$ are independent. The two-pair problem fails, so use the labels of \eqref{eq:quadrangle}.

Suppose $y_2\notin L$. We could send $y_2$ as singleton. If we put $y_1$ with $x_2$ at $p$, the triple there is independent. Failure would force $y_3\in\lin q{x_1}$ at the other column. If we instead put $y_1$ with $x_1$ at $q$, the triple there is independent. Failure would force $y_3\in\lin p{x_2}$. The two lines are distinct and already contain $y_2$. Their intersection has rank one, forcing $y_3$ parallel to $y_2$, contrary to independence of $Y$. Thus $y_2\in L$. Interchanging the indices also gives $y_1\in L$.
\end{proof}

The proof does not assume that an alternative singleton leaves a pair independent modulo $q$. It uses two particular assignments after changing the singleton. This detail is needed because a pivot preserving independence modulo $q$ might be unique.

\subsection{Resolving the obstruction with one swap}

\begin{theorem}[Two possible ends]\label{thm:twoends}
Let $p,x_1,x_2$ be a basis, let $z,v,w$ be another basis, and let $Y$ be a third basis. Choose one of the following two options.
\[
\begin{array}{c|cc}
           &q& L\\ \hline
      1&w&\lin zv\\
      2&v&\lin zw
\end{array}
\]
There is a choice for which one can send a member of $Y$ outside $L$ to the singleton column and split its other two members with $x_1,x_2$ between $p,q$ to give two bases.
\end{theorem}
\begin{proof}
Suppose both choices fail. By Lemma~\ref{lem:forced} each of the two lines contains two members of the same three-element basis $Y$. They have a common member, which must be parallel to $z$ since $z,v,w$ are independent. Denote the common member by $y$.

In either failure the crossing obstruction places $y$ on exactly one of the lines $\lin p{x_1},\lin p{x_2}$. The choice of this index is fixed by $p,X,y$ and does not depend on the option, since $y$ is not parallel to $p$. Write the index as $i$ and the other as $i'$. Both failures put $y$ on $\lin w{x_{i'}}$ and on $\lin v{x_{i'}}$. In the crossing obstruction $y$ cannot be parallel to $x_{i'}$ because $y\in\lin p{x_i}$ and $p,x_1,x_2$ are independent. Thus the line $\lin y{x_{i'}}$ contains both $v$ and $w$. This contradicts independence of $z,v,w$.
\end{proof}

The two options consist of switching the roles of just two fixed entries. The pair $X$ itself is not changed. In particular any decisions made in obtaining $X$ remain valid after the choice between the two options.

\section{Cyclic lists of rank-three bases}\label{sec:cycle}

Let $t\ge3$ and write rows and columns as residues modulo $t$. In row $i$ we receive three elements forming a basis in a fixed rank-three matroid. We must place them in columns $i,i+1,i+2$. Write $u_i,v_i,w_i$ for the entries in these respective columns. The required column triples are
\[
                           w_{i-2},v_{i-1},u_i.
\]

\begin{theorem}[Cyclic placement with a pending transposition]\label{thm:cycle}
The first $t-3$ rows can be placed sequentially on arrival. In the next row its first entry can be fixed on arrival. When the last two rows are supplied, the remaining two entries of that row and all entries of the last two can be placed to meet every column requirement. If $t\ge4$, the order of the first row may be prescribed arbitrarily.
\end{theorem}

\begin{proof}
First suppose $t\ge4$. Index rows by $0,\ldots,t-1$. Call the first $t-2$ rows, through $t-3$, the internal rows. The two others will close the cycle. In the first row choose any order and set $p=u_0$.

Choose $u_1$ outside $\lin p{v_0}$ so that $w_0,v_1,w_1$ form a basis. Lemma~\ref{lem:pivot} provides such a choice since $w_0$ lies outside $\lin p{v_0}$. The two unused entries can be taken in either order for now. The initial line
\[
                          L_0=\lin{v_0}{u_1}
\]
is defined and avoids $p$. For each successive internal row $i\ge2$ choose $u_i$ outside $\lin{w_{i-2}}{v_{i-1}}$ so that $w_{i-1},v_i,w_i$ form a basis. This is again the pivot lemma, using the independent triple from the previous step. It completes column $i$ and gives exactly the next induction hypothesis. Fix the remaining order of every internal row except the very last. For the last internal row keep $v_{t-3},w_{t-3}$ available for interchange. This interchange affects none of the completed columns and leaves $L_0$ fixed even when $t=4$.

There are now four columns to finish. Their current contents are shown below, with the two unplaced rows denoted by $Y$ in row $t-2$ and $X$ in row $t-1$.
\[
\begin{array}{c|c|c}
 \text{column}&\text{already present}&\text{rows needed}\\ \hline
 0&p&X,Y\\
 1&v_0,u_1&X\\
 t-2&w_{t-4},v_{t-3}&Y\\
 t-1&w_{t-3}&X,Y
\end{array}
\]
Choose the singleton from $X$ outside $L_0$ so the remaining pair $x_1,x_2$ is independent with $p$. This is Lemma~\ref{lem:pivot} once more. Theorem~\ref{thm:twoends} now applies with
\[
                      (z,v,w)=(w_{t-4},v_{t-3},w_{t-3}).
\]
It chooses the order still open in the last internal row, gives the singleton from $Y$ and solves both shared columns. This proves the claim for $t\ge4$.

For $t=3$ the two singleton columns in the table would coincide. Choose $p=u_0$ arbitrarily and retain $v,w$ from row zero for a possible swap. Let rows two and one be $X,Y$ respectively. In row $X$ choose a singleton $z$ outside $\lin vw$ so that its remaining pair $x_1,x_2$ is independent with $p$. Put $z$ into column one. Since $z,v,w$ form a basis, the two options in Theorem~\ref{thm:twoends} give the order of $v,w$ in columns one and two. The singleton from $Y$ completes column one and the two pair assignments complete columns zero and two. This proves the remaining case.
\end{proof}

\begin{corollary}[Chan's theorem in rank three]\label{cor:chan}
Three bases of an arbitrary rank-three matroid can be permuted into three basis columns. The order of any one of the rows may be prescribed.
\end{corollary}
\begin{proof}
Take $t=3$. Relabel the three columns after obtaining the placement to respect the prescribed order. In the square case every cell is available to the corresponding row.
\end{proof}

The last relabelling argument should only be used with the square incidence pattern. For a longer cyclic list an arbitrary permutation of the columns will generally change the set of allowed cells.

\subsection{The opposite orientation}

The same protocol works if row $i$ occupies $i,i-1,i-2$. One can simply relabel the column $k$ by $k+2$, leaving the row order unchanged. More generally suppose the destinations can be relabelled so that row $i$ meets a fixed cyclic translate of three consecutive destinations starting at $i$. Translations and a change from one of the above orientations to the other do not change the number of rows that can be placed before the final disclosure.

This observation will matter in our flag schedule. The grade destinations are derived from actual columns by first collapsing several of them into a single destination. The row order in the protocol has to be the same for all grades. Changing the labels of destinations separately for each grade is harmless. Permuting the order of arriving rows separately for different grades would not be harmless.

\subsection{The fully adapted case}

As an application, take a flag with increments at most three and $n$ adapted rows. Put $n$ consecutive symbols in groups of sizes $d_1,\ldots,d_s$ in the cyclic group of order $n$. In row $r$ put the cells of grade $j$ in columns $r+a$ with $a$ running over the symbols in group $j$. Thus the row has the right incidence for every grade, and the grades partition its cells. Each column gets exactly $d_j$ entries of grade $j$.

For an increment of three use Theorem~\ref{thm:cycle} in the grade minor. For an increment of two use the cyclic pair assignment below, and for a singleton just put the given entry in its unique cell. The resulting columns are bases by the increasing-grade argument of Section~\ref{sec:notation}. This proves the fully adapted rearrangement with the last three rows disclosed together, recovering the cyclic existence result stated in~\cite{Farhat} and recording the disclosure order of our proof.

In particular for $n\ge3$ the first $n-3$ rows of this schedule are placed on separate arrivals. In row $n-2$ all singleton and double grades can be fixed, and in each triple grade only a swap remains undecided. These decisions are compatible because the underlying sets of cells for the grades are disjoint.

\section{Rank-two assignments and refined grades}\label{sec:cycles2}

In rank two we need an online statement for more general incidence patterns. We give two proofs. The first is entirely combinatorial. The second explains the alternating calculation often used for this step and records its precise dependence on the auxiliary field.

\subsection{Cycles with two entries per row}

Let a finite bipartite multigraph have rows on the left and destinations on the right. Suppose all degrees are two. Each row is given two nonparallel elements of a rank-two matroid and must put one on each incident edge. We want two nonparallel elements at each destination.

\begin{lemma}\label{lem:twocycle}
The assignments can be made irrevocably in any arrival order of the rows.
\end{lemma}
\begin{proof}
A component is an alternating cycle, with a possible component consisting of two parallel edges. A two-edge component simply receives the given basis. For the other components label elements by their parallel classes, so a given row always has two different labels.

Fix one orientation of each cycle. When the first row is placed its two labels are distinct. Afterwards the unplaced rows of that component occur in runs between already placed rows. At either end of a run there is a label already facing the run at the boundary destination. Maintain the invariant that these two labels are different. It holds after the first placement even if that row is the only placed one.

Suppose a new row in a run supplies distinct labels $a,b$, and the old boundary labels of the run are $c,d$ in order. Place $a,b$ in an order whose first entry differs from $c$ and whose second entry differs from $d$. This is possible by the two-by-two matching rule since both pairs are distinct. If the new row abuts an old one, the corresponding boundary destination is now satisfied. On either side with rows still unplaced the new boundary labels are different. This proves the invariant and eventually fills all destinations.
\end{proof}

In particular, rows and destinations can be labelled cyclically with row $r$ sending to destinations $r$ and $r+1$. The proof also works when the same two destinations receive both entries of two rows in the ordinary rank-two square.

\subsection{An alternating proof}

Choose a different rational number $\alpha$ for each parallel class encountered and represent its label by $(1,\alpha)$ over $\mathbb Q$. This only represents the rank-two dependence pattern. It imposes no representability hypothesis on the ambient matroid.

Order the two incident edges at each vertex of a component. Multiply the determinants of the two vectors at all destinations. For an unplaced row alternate the product over the two possible orders of its vectors on the edges. Alternate independently at every unplaced row. The result is bilinear alternating in the two variables of each such row. Consequently it equals
\[
                   c\,\prod_{\text{unplaced }i}\det(a_i,b_i)
\]
for a coefficient $c$ depending on the already fixed entries and the incidence orders.

Initially take the two standard vectors at every row to evaluate $c$. Exactly two assignments give a nonzero product, the two alternating colourings around the cycle. Changing from one to the other reverses both entries at every row and every destination. The number of row signs and the number of determinant signs changed are the same. Therefore the two contributions have the same sign, giving $c=\pm2$.

Upon receipt of a row with nonzero determinant, the difference between the two possible successor coefficients equals the old coefficient times that determinant, up to the fixed ordering convention. A nonzero coefficient thus permits a nonzero successor. At the end the product of the destination determinants is nonzero. This proves Lemma~\ref{lem:twocycle} again.

Using $\mathbb Q$ here avoids a spurious restriction from the factor two. Over characteristic two this particular coefficient would vanish. The combinatorial argument and the arbitrary choice of labels over $\mathbb Q$ each show why the underlying rank-two placement remains possible. This is distinct from an argument using the actual higher-rank vector coordinates, where changing fields without a representation would not be justified.

\subsection{Refining a grade}

Suppose a grade of rank $d$ has a fixed refinement into increments one and two. Assume each row is adapted to the refinement as well. The grade cells are indexed by $d$ symbols such that every row and every destination receives each symbol once. A destination may consist of cells in several actual columns. It need only have one occurrence of each symbol.

Partition the symbols according to the refined increments. At a singleton symbol there is no decision. At a pair of symbols the incident cells give a two-regular bipartite multigraph of rows against destinations. Use Lemma~\ref{lem:twocycle} in the corresponding rank-two minor. The decisions are compatible because the refined symbol sets are disjoint.

\begin{proposition}\label{prop:refined}
Under these assumptions, the grade can be filled online in any order of the rows so that the entries at each destination form a basis in the grade minor.
\end{proposition}
\begin{proof}
At a destination the entries are independent in each successive refined quotient, and their sizes sum to $d$. Adding them in the order of the refined flag proves independence in the grade minor.
\end{proof}

A useful application is a triple grade admitting a fixed refinement $1+2$ or $2+1$. Then all early rows can be placed separately instead of holding back the final three for Theorem~\ref{thm:cycle}. The refinement is an assumption about the incoming bases. A rank-three matroid may have many intermediate flats without any one of them being saturated by every incoming basis.

\section{Compressing the early schedule}\label{sec:compression}

Take an integer $q\ge1$ and increments $d_j\in\{q,q+1\}$. The last $q$ rows will be unrestricted. Set $R=n-q$, the number of early rows. Partition the columns into consecutive intervals
\[
        T_j=\{a_j,a_j+1,\ldots,a_j+d_j-1\},\qquad
           a_j=\sum_{h<j}d_h.
\]
Use zero-based column indices. For grade $j$ make $d_j$ abstract symbols with the same indices as $T_j$. We call $T_j$ the home group of this grade. Every column outside $T_j$ is a foreign column for grade $j$.

The goal is to give each foreign column a full basis of grade $j$ from the early rows. If $d_j=q$ this consumes every early entry of the grade. If $d_j=q+1$ there remain exactly $d_j$ entries of the grade, one to be placed in each home column. Their union must be a basis of the grade. We therefore treat these $d_j$ separate cells as a \emph{single} extra destination. The number of destinations is in either case
\[
             (n-d_j)+(d_j-q)=R.
\]
Each destination should receive each symbol once. At the same time the cells for the different grades must partition every early row. An additional cyclic requirement will let us handle unrefined rank-three grades.

\subsection{The explicit schedule}

Suppose $R>0$. Number the early rows by residues modulo $R$. For every grade $j$ and every symbol $s\in T_j$ place a cell of that grade at each foreign column $c$ according to the following row rule,
\begin{equation}\label{eq:foreign}
 r\equiv
 \begin{cases}
        c-s & c<a_j,\\
        c-q-s & c\ge a_j+d_j
 \end{cases}
 \pmod R.
\end{equation}
If $d_j=q+1$, for the home column $c=a_j+h$ with $0\le h\le q$ use the single cell with
\begin{equation}\label{eq:home}
             s=a_j+q-h,\qquad r\equiv h-q\pmod R.
\end{equation}
If $d_j=q$ no home cell is used.

\begin{lemma}[No cell conflicts]\label{lem:schedule}
These rules fill every early cell exactly once. Each row receives each symbol once. For each grade its destinations can be put in cyclic order so that row $r$ meets consecutive destinations labelled by $r+s$ for the symbols $s$ of that grade, with multiplicity if necessary.
\end{lemma}
\begin{proof}
Fix a column $c\in T_i$. Symbols from earlier groups run over $0,\ldots,a_i-1$ and by \eqref{eq:foreign} occupy the integer interval
\[
                        [c-q-a_i+1,\ c-q].
\]
Symbols from later groups run over $a_i+d_i,\ldots,n-1$ and occupy
\[
                        [c-n+1,\ c-a_i-d_i].
\]
Intervals with no symbols are empty. When $d_i=q$ the intervals are consecutive. When $d_i=q+1$ they leave exactly the one integer $c-a_i-q$ between them, supplied by \eqref{eq:home}. Their union with the home row if present is the interval $[c-n+1,c-q]$ of $R$ consecutive integers. Modulo $R$ this gives each early row exactly once.

Now fix a grade $j$. Relabel foreign destinations $c<a_j$ by $c$ and those $c\ge a_j+d_j$ by $c-q$. If there is a home destination give it the single label $a_j$. The labels are exactly $0,\ldots,R-1$. At every destination of label $b$ the row of symbol $s$ satisfies
\[
                            r\equiv b-s\pmod R.
\]
This holds in the home destination as well by \eqref{eq:home}. Thus for fixed $s$ every row occurs once. The symbols of the grade are consecutive, which gives the last assertion.
\end{proof}

With two or more groups we have $R\ge\max_j d_j$ since the other groups contribute at least $q$. The destination list then has no repeated neighbour for a row of a fixed grade. With a single group of size $q+1$ there is just one early row. Its home cells are its entire basis and the scheduling problem is trivial. With a single group of size $q$ there are no early cells. These cases can be handled separately wherever a cyclic list of length at least three is used.

\subsection{A mixed example}

For $q=2$ and increments $2,3,2$ there are $R=5$ early rows. Denote the three grades by $A,B,C$. The rule gives the following array of grade labels. A star denotes the single home entry in its column.
\[
\begin{array}{c|cc|ccc|cc}
 r&0&1&2&3&4&5&6\\ \hline
 0 &C&C&A&A&B^{*}&B&B\\
 1 &B&C&C&A&A&B&B\\
 2 &B&B&C&C&A&A&B\\
 3 &B&B&B^{*}&C&C&A&A\\
 4 &C&B&A&B^{*}&C&B&A
\end{array}
\]
To explain how to read the rule, the two grade-$A$ symbols $0,1$ go in each row to the columns with compressed labels $r,r+1$ outside $T_A$. In particular their positions rotate through the five foreign columns. The grade-$B$ home entries occur in rows $3,4,0$, respectively, with symbols $4,3,2$. The following destination table specifies the arrangement directly, independent of how the grade array is displayed:
\[
\begin{array}{c|ccccc}
 \text{compressed label}&0&1&2&3&4\\ \hline
 A&2&3&4&5&6\\
 B&0&1&\text{home}&5&6\\
 C&0&1&2&3&4
\end{array}
\]
Each row of this table lists the actual foreign columns in their compressed order and, for $B$, the extra destination. In a fixed early row $r$, choose the two or three labels $r+s$ modulo five for that grade. If a chosen label is home, use the specified home column for that row.

\subsection{Using the order of the arrivals}

With increments two or three and $q=2$, fill every double grade by Lemma~\ref{lem:twocycle}. In an unrefined triple grade use Theorem~\ref{thm:cycle} after translating its destination labels. Every triple uses the same cyclic order of the early rows, so every decision in the first $R-3$ rows is made on arrival. There is at most one pending swap per unrefined triple in the next row. The remaining two rows can be supplied together. For a refined triple Proposition~\ref{prop:refined} lets all early arrivals be separate.

When $q=3$ and all increments equal three, there are no home cells. The same cyclic argument applies. An alternative, if the early rows arrive in triples, is to send each triple of rows to a shifted group of three columns and apply Corollary~\ref{cor:chan} separately in every grade. The cyclic rule needs joint disclosure only at the end of the early sequence.

\subsection{A schedule without the cyclic requirement}

For some applications it suffices to construct the right incidences with no cyclic order. Start with the complete bipartite graph from the $n$ symbols to the $n$ columns. Within each group reserve $q$ disjoint perfect matchings. When the group size is $q$, reserve the whole internal complete bipartite graph. When the size is $q+1$, reserve all cyclic shifts except the identity. Combine the reservations across groups, leaving a regular bipartite graph of degree $R$.

Hall's theorem~\cite{Hall} gives a perfect matching in any positive-degree regular bipartite graph, by counting the edges from an arbitrary subset of one side into its neighbours. Remove perfect matchings successively. The resulting $R$ matchings are the early rows. They realize the same destination requirement, with the retained home edges forming one destination. In this variant independent decisions for all cells are justified by Proposition~\ref{prop:refined} when the grades have refinements of width at most two.

This alternative explains why unrefined triples require special attention. A general factorization produces a three-regular incidence graph, and our rank-three lemma requires a particular cyclic graph. No assertion about arbitrary three-regular incidence graphs is being used.

\section{Mixed increments and unrestricted final bases}\label{sec:mixed}

We combine the cyclic placement with the allocation results. In a group $T_i$ temporarily discard any home entry from each column. Call the resulting set its foreign part. By Lemma~\ref{lem:missing} the foreign part is independent of size $n-d_i$ and its closure contains $F_{i-1}$ and is complementary to the image of $F_i$ modulo $F_{i-1}$.

\begin{definition}\label{def:common}
A group has a common closure if the foreign parts of all its columns span the same flat $U_i$. Home entries do not enter this condition.
\end{definition}

There are several ways to ensure this condition from the incoming rows. A direct sufficient condition is that for every $j>i$ all grade-$j$ entries sent into $T_i$ lie in a single rank-$d_j$ flat, allowed to depend on $i$ and $j$. Each column of $T_i$ receives $d_j$ independent elements from this flat and spans it. All lower grades span $F_{i-1}$, so the closures agree. Only the higher grades matter.

More generally the condition is equivalent to the single rank bound
\begin{equation}\label{eq:unionbound}
        r\left(F_{i-1}\cup
          \bigcup_{c\in T_i}\{\text{entries of grades }j>i
                                    \text{ in column }c\}\right)
                       \le n-d_i .
\end{equation}
Indeed each individual foreign part attains rank $n-d_i$ inside the set's closure. Conversely common closure contains the set. To obtain a placement-independent sufficient condition, take for each $j>i$ the entire grade-$j$ parts of all early rows directed even partially to $T_i$ at that grade. Use their union in \eqref{eq:unionbound}. This can be an assumption on the row sequence without being information needed in the early placement rule.

\subsection{Two final bases}

\begin{theorem}[Mixed pairs and triples]\label{thm:mixed}
Suppose all increments belong to $\{2,3\}$ and the first $n-2$ bases are adapted. Use the schedule of Section~\ref{sec:compression} with $q=2$ and the grade assignments given there. Assume the resulting columns satisfy the following conditions.
\begin{enumerate}
\item Each triple group has common closure.
\item For each pair group the two foreign closures give a matching in the sense of Theorem~\ref{thm:transfer} in the corresponding contraction.
\end{enumerate}
The early placement accepts any two final bases disclosed together. All but the last three early rows may be placed on separate arrivals, with the first of the last three requiring at most one deferred swap per triple grade. If all triple grades admit fixed refinements of width at most two adapted to the early rows, all the early rows may be placed irrevocably on arrival.

The statement applies in a fixed rank-preserving extension provided the matching hypotheses hold there. Common closures persist without any further hypothesis.
\end{theorem}
\begin{proof}
The scheduling results give a grade basis in each foreign column for that grade. For a triple they give a grade basis in the single extra destination formed from the three home cells. Treat the trivial one-group case by Corollary~\ref{cor:chan} when the rank is three or by the ordinary rank-two matching when it is two.

Write the two late bases as $B,D$. Proceed by increasing grade, maintaining that the two unused sets are bases of $M/F_{i-1}$. For a pair group use Theorem~\ref{thm:select} on the first current basis and Lemma~\ref{lem:exits} on the second. These operations complete its columns and leave bases of $M/F_i$ in both rows.

At a triple group work in $M/F_{i-1}$ with the image of $F_i$ of rank three and the common complementary centre. By Lemma~\ref{lem:one} take three elements from each current basis forming a basis modulo that centre, leaving the rest a basis modulo the image of $F_i$. Equivalently the two selected triples are bases in $M/U_i$ and the unused sets are bases of $M/F_i$.

The home entries of this group together form a third basis in $M/U_i$ by Lemma~\ref{lem:missing}. Regard them as a single auxiliary row in a three-by-three square in the contraction. They may have come from different actual rows. Apply Corollary~\ref{cor:chan}, then align the auxiliary row with its already fixed home cells by a permutation of the three local column labels. This is a relabelling of the solution in the common contraction. It moves no actual early entry. Place the two selected triples of the late rows according to the relabelled solution. All three columns are now bases in the original matroid.

This establishes the induction step for either group size. At the end both late rows are exhausted. The assertions about disclosure follow from the schedule. Equalities of old closures in the same rank-preserving extension follow from Lemma~\ref{lem:extension}.
\end{proof}

\begin{corollary}[An odd-rank case]\label{cor:odd}
Suppose $n=2a+3$ and the flag consists of $a$ increments of two followed by one of three. In any of the classes of Theorem~\ref{thm:main}, the first $n-2$ adapted bases admit a placement accepting every pair of late bases supplied together. There is no common-span hypothesis on the incoming grade parts.
\end{corollary}
\begin{proof}
The final group has no higher grades. Its foreign parts all span $F_a$. Every pair group has a matching by the class hypothesis. Apply Theorem~\ref{thm:mixed}.
\end{proof}

The same proof works for an arbitrary matroid under the adjacency test at the pair groups. In rank five the first pair of centres has rank three. Adjacency there asks for rank at least two in their intersection. The theorem does not claim this automatically for every rank-five prefix.

\subsection{Three final bases}

\begin{theorem}\label{thm:three}
Let the flag have increments three throughout. Suppose $n-3$ adapted bases are supplied and their placement by the compressed schedule with $q=3$ has common closure at each group. Any three final bases in any rank-preserving extension can be placed jointly. The early rows admit the same disclosure rule as in Theorem~\ref{thm:mixed}.
\end{theorem}
\begin{proof}
No home entry occurs. In each successive contraction use Lemma~\ref{lem:one} independently on the three current bases. The three triples thus selected are bases of the same rank-three contraction. Corollary~\ref{cor:chan} fills that group. After the last group all rows have been used in full. Equalities of foreign closures persist in every extension.
\end{proof}

\subsection{A rank-independent reduction}

The next statement records exactly where an unrestricted higher-rank theorem would be needed if the block size were increased.

\begin{theorem}\label{thm:general}
Let the flag have increments $d_i\in\{q,q+1\}$. Suppose the first $n-q$ bases admit a placement on the schedule of Section~\ref{sec:compression} with a basis at each grade destination and with common closure $U_i$ in every group. Then any choice of $q$ late bases reduces to a family of square Rota problems in the contractions $M/U_i$, one per group. For $d_i=q+1$ one row of the corresponding local problem is prescribed in its given order. It suffices that each of these square Rota problems be solvable without prescriptions.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:one} successively to each of the $q$ late rows, obtaining a basis for each contraction. In a group of width $q$ these are all the rows of the local square. In width $q+1$ add the home entries as a single prescribed basis. A solution of the square without prescriptions can be relabelled so that this one row has its prescribed order, since its occurrences are individually labelled. Put the late entries into the corresponding columns. Each foreign part is a basis of $U_i$, so independence in the contraction gives a basis of the original matroid.
\end{proof}

For this reduction an online prefix can always be obtained when the early rows are adapted to refinements of width at most two in each grade and the common closure condition holds for the resulting placement. There is no assertion that the arbitrary local problems in growing rank are solved. In particular an attempt to use several home destinations in the same group would face an additional difficulty. One permutation can align a prescribed row. It generally cannot align two prescribed rows independently.

\subsection{A simultaneous allocation formula}

There is an alternative to the successive use of Lemma~\ref{lem:one} for groups with common closures. It makes the comparison with partition exchange explicit. Suppose there are arbitrary increments $d_i$, and $U_i$ are flats satisfying \eqref{eq:complement}. The rank inequalities
\[
                   \gain{S}{U_i}\ge d_i+r(SF_{i-1})-r(SF_i)
\]
follow by the same calculation as \eqref{eq:telescope}. Telescoping now gives
\[
                      \sum_{i=1}^s\gain{S}{U_i}\ge r(S).
\]
For every $S$ inside a basis this right side equals $|S|$. The matroid partition theorem allocates that basis into independent sets of the indicated contractions. Their ranks sum to $n$, forcing equality in every group. This proof also allows all the local rows to be specified before any local square problem is solved.

The successive proof supplies an extra invariant. After each group the unused set is a basis of a particular contraction by a flag flat. This is the reason we used it in the mixed theorem, where some pairs have different centres and a single allocation to a common contraction would not suffice.

\section{One unrestricted row with overlapping triples}\label{sec:onelast}

The rank-three construction has another application. Here all but one row are adapted and no common foreign closures are assumed. We give a condition for a triple grade to accept every possible last basis even in arbitrary extensions. It concerns a point shared by two of the incoming grade bases. This is a different hypothesis from a fixed refinement for every row or a binary representation of the grade.

\subsection{A cyclic list with its last row missing}

In the cyclic convention of Theorem~\ref{thm:cycle}, suppose rows $0,\ldots,t-2$ are given and row $t-1$ is left empty. Exactly three columns are missing an entry, namely $t-1,0,1$. Each should already contain an independent pair. Denote the lines spanned by these pairs by $A,B,C$ in that order.

\begin{lemma}[A shared point]\label{lem:shared}
Suppose the bases in rows $0$ and $t-2$ have a common point $p$, allowing parallel representatives. There is a placement in which all full columns are bases and the three deficient columns span lines satisfying
\begin{equation}\label{eq:triangle-witness}
                p\in A\cap B,\qquad p\notin C,\qquad A\ne B .
\end{equation}
For $t\ge4$ it suffices to know the shared point at row zero, to place the first $t-3$ rows on arrival, and to see the last two supplied rows together. If the point is not announced in advance, the same existence assertion holds with all supplied rows disclosed together.
\end{lemma}
\begin{proof}
For $t=3$, put $p$ in column zero of row zero and write the other two entries as $v,w$ in columns one and two. In row one put its representative of $p$ in column two. Its other two entries can be assigned to columns one and zero so that the first is independent with $v$ modulo $p$ and the second independent with $w$ modulo $p$. This is the ordinary rank-two matching in the contraction by $p$. The first independence keeps $p$ off $C$. The second makes $A$ and $B$ distinct. All deficient pairs are independent.

Now suppose $t\ge4$. Start Theorem~\ref{thm:cycle} with $u_0=p$ and carry out the internal choices through row $t-3$, holding its last two entries for a possible interchange. Thus $C=\lin{v_0}{u_1}$ misses $p$ and the two remaining options are
\[
                       (q,L)=(w,\lin zv)
                   \quad\text{or}\quad(v,\lin zw)
\]
with $z,v,w$ a basis. Row $t-2$ is a basis $\{p,a,b\}$, using the parallel representative of $p$ in this notation. We must send a singleton outside $L$ to complete column $t-2$. Call the two other entries $e,f$, placed respectively with $q$ and $p$.

First choose an option with $q\ne p$ and $L\ne\lin ab$. Here and throughout this argument equality of points includes parallelism. If one of $v,w$ equals $p$, choose the other as $q$. Its associated line $L$ contains $p$ and hence is not $\lin ab$. If neither equals $p$, the two possible lines are distinct, so one works.

Choose the labels so that $a\notin L$. If $b\notin\lin pq$, use $a$ as singleton and take $e=p$, $f=b$. This gives $A=\lin pq$ and $B=\lin pb$, as required. If $b\in\lin pq$ and $b\notin L$, use $b$ as singleton instead and take $e=p$, $f=a$. Indeed $a\notin\lin pq$ since $p,a,b$ are independent.

The only remaining case is $b\in\lin pq\cap L$. As $q\notin L$, the point $b$ is distinct from $q$. Also $b\ne p$ by the row basis condition. Thus $p\notin L$, for otherwise $L$ would contain $q$. Send $p$ as singleton and take $e=b$, $f=a$. Again $A=\lin pq$ and $B=\lin pa$ are distinct, both contain $p$, and $C$ is unchanged. These choices use exactly the three elements of row $t-2$ and complete the proof.
\end{proof}

There is an important difference from the earlier crossing obstruction. We are no longer arranging the entries of the final row after seeing them. We construct lines with specified old witnesses. These witnesses will certify enough gain in every later extension.

\subsection{From witnesses in a grade to rank inequalities}

Suppose a grade of rank $d$ is missing one element in each of $d$ different columns. In the other grades of each such column a full basis is present. In the deficient grade the $d-1$ present elements are independent modulo the preceding flat. Thus the column spans a hyperplane $H$ containing $F_{i-1}$.

In the contraction by $F_{i-1}$, the trace of $H$ on the grade flat $F_i$ is exactly the closure within that flat of the $d-1$ present elements. To see this, any grade element outside that closure would restore a basis of the grade and therefore of the whole column. In particular every nonincidence on the grade used below gives an actual nonincidence with the column hyperplane. It persists after rank-preserving extension for the chosen old elements.

\begin{lemma}[Ordered witnesses]\label{lem:ordered}
For a set $\calA$ of $h$ column hyperplanes from grade $i$, suppose there are old elements $e_1,\ldots,e_h\in F_i$ and an ordering $H_1,\ldots,H_h$ of the hyperplanes such that
\[
                  e_j\notin H_j,\qquad e_k\in H_j\quad(k<j).
\]
Then in the original matroid and every rank-preserving extension,
\[
                      \gain{F_i}{\bigcap_{H\in\calA}H}\ge h .
\]
\end{lemma}
\begin{proof}
Starting with the intersection, add the elements in their given order. At step $j$ every old member of the growing set belongs to $H_j$ but $e_j$ does not, so rank increases by one. The same relations hold in the new closures in every extension.
\end{proof}

For lines satisfying \eqref{eq:triangle-witness}, the three corresponding hyperplanes admit such witnesses in the order $C,B,A$. First add $p$, which misses $C$. Next add a point of $A$ outside $B$, available among the two entries spanning $A$ in the grade. Finally add any old grade element outside $A$, available from an adapted row. The order of the witnesses verifies the lemma. For a subfamily keep the corresponding subsequence of witnesses and hyperplanes. For a double grade it suffices that the two partial columns have distinct points modulo the preceding flat. Each point witnesses exclusion from the other hyperplane, and one more grade element completes the list. A singleton grade uses any one of its old representatives.

\subsection{A universal last basis}

\begin{theorem}[One unrestricted basis after a shared point]\label{thm:single}
Let $n\ge3$ and take a flag with increments at most three. Suppose $n-1$ adapted bases are supplied. In each triple grade assume either
\begin{enumerate}[label=\textup{(\roman*)}]
\item a fixed refinement of width at most two to which all the early rows are adapted, or
\item a point of the grade minor shared by the first and last supplied rows.
\end{enumerate}
There is a placement accepting every basis of every rank-preserving extension as the last row. The shared points may be different in different grades. If the points and refinements are specified in advance, the first $n-3$ supplied rows can be placed sequentially and the final two supplied rows together.
\end{theorem}

\begin{proof}
First refine all grades of type \textup{(i)}, so the flag has only singleton, double and shared-point triple grades. Use the cyclic schedule on all $n$ rows from the fully adapted case of Section~\ref{sec:cycle}. Leave row $n-1$ unplaced. Its prescribed grade labels will serve only to group the columns according to which grade is deficient.

For a singleton grade there is no choice. At a double grade the incidence pattern is a cycle with one missing row. The run invariant of Lemma~\ref{lem:twocycle} leaves two distinct boundary labels when this row alone is unplaced. Thus the deficient columns have distinct points in the quotient. For a triple grade the translation of the column labels puts the schedule in the form of Lemma~\ref{lem:shared} with $t=n$. Use that lemma. All full destinations now have bases, and the deficient columns have the required witnesses. The disclosure statement follows because the row order was the same at every grade.

Each column now spans a hyperplane. Let $J$ be any nonempty set of columns, and put $S$ equal to the intersection of their hyperplanes in a chosen extension. Write $J_i$ for those deficient at grade $i$. Let $W_i$ be the intersection only over $J_i$, using the entire ground set when the subfamily is empty. The preceding construction and Lemma~\ref{lem:ordered} show
\[
                         \gain{F_i}{W_i}\ge |J_i|.
\]
Each $W_i$ contains $F_{i-1}$ and $S$. Hence
\[
              r(SF_i)-r(SF_{i-1})
                    =\gain{F_i}{SF_{i-1}}
                    \ge\gain{F_i}{W_i}\ge |J_i|.
\]
Summing gives $n-r(S)\ge |J|$. This is precisely Proposition~\ref{prop:hall}. The last basis can be placed globally, without respecting any of the provisional grade labels for that row.
\end{proof}

\begin{example}[A nonbinary triple without a common refinement]
Consider the uniform rank-three matroid on the seven distinct points $p,a,b,c,d,e,f$. Three early grade bases may be
\[
                      \{p,a,b\},\quad\{a,c,d\},\quad\{p,e,f\}.
\]
The first and last share $p$. No point is common to all three, and every line of the uniform matroid consists of exactly two points. A common refinement of type $2+1$ would require a pair in all three bases and a refinement of type $1+2$ would require a common point. Both are impossible. The union contains a restriction isomorphic to the uniform rank-three matroid on five points, which is nonbinary since contraction of a point gives a rank-two matroid with four distinct points. A binary rank-two representation has only three points.

Take the direct sum with a rank-one point and use that point in each of the three early rows. The resulting rank-four instance satisfies Theorem~\ref{thm:single} with a triple and a singleton. In larger examples one can repeat the middle grade basis or insert any additional adapted rows between the two distinguished rows. The hypothesis continues to depend only on the first and last grade triples.
\end{example}

\section{Further directions and precise limits}

\subsection{A local relaxation problem}

Theorem~\ref{thm:tight} suggests a more general target for the two-row problem. After selecting a pair from $B$, the upper hyperplanes may depend on that pair. One possible approach is to choose the upper arrangement to avoid the tight intersections that witness a failure. For a given ordering of the grades the constraints on the upper arrangement are explicit.

\begin{question}
In an arbitrary matroid with a paired flag, suppose each foreign column contains a basis at each nonomitted grade. Given a penultimate basis, can it be placed so that the resulting hyperplanes satisfy \eqref{eq:global-hall}, without requiring the last basis to leave bases in all the intermediate contractions?
\end{question}

A positive answer would give the conclusion of Theorem~\ref{thm:main} for arbitrary matroids with a fixed ambient ground set. The example in Section~\ref{sec:obstruction} shows why demanding a positive answer with the intermediate requirement is too strong. It also illustrates that failure of a conditional inequality is not in itself evidence against a positive answer to this question.

\subsection{Information available to the player}

The only place where our general paired strategy needs elements of the ambient matroid beyond the current rows is the edge test for two hyperplanes. Even if the four-set condition is promised, the graph may have edges that are invisible on the restriction so far. In a vector space the projected directions can be obtained from the representation. In a general rank oracle model one must specify which labels are available for rank queries. A separate question is whether a strategy using only revealed labels can obtain the same guarantees in every member of a specified class.

The projective protection bound leaves another numerical question. The proof charges one point to each pair with distinct centres and no existing separating witness. The entire collection of hyperplanes may admit a different proof of Hall's inequalities using fewer points. A lower bound for arbitrary independent normals would not by itself prove optimality here, since the flag supplies many prescribed incidences.

\subsection{Two kinds of cyclic constraints}

The cycle in Lemma~\ref{lem:twocycle} permits any order of arrival because each unplaced run is controlled by two boundary labels. The rank-three argument uses an ordered sequence of points and lines. It leaves one choice available at the end to remove a specific crossing. A general three-regular bipartite graph does not come with these consecutive triples. Extending the argument to such graphs would give further freedom in scheduling the mixed flag. It would also require a replacement for the two-end choice of Theorem~\ref{thm:twoends}.

Finally, the reduction for $q,q+1$ allows the local squares to depend on the actual contracted matroids. Solving a larger local rank, or a class of local ranks preserved by the relevant contractions, would yield more unrestricted final rows under the same structural assumptions. This implication is conditional. The present proofs use only the rank-two and rank-three square results when making unconditional claims about mixed block sizes.

\section*{Disclosure}
This manuscript was developed with substantial AI assistance in mathematical research, literature search, drafting and proof review. No formal verification or numerical experiment is claimed.

\end{document}